%% file: main.tex
\documentclass[a4paper,11pt,reqno]{amsart}
\input{macros}

\pdftrailerid{}
\newcommand{\papertitle}{Factorizations of the complete graph\texorpdfstring{\\}{} into many small and a few large regular factors}
\hypersetup{pdftitle={\papertitle},pdfauthor={Emma Vine},pdfdisplaydoctitle=true}

\begin{document}

% amsart sets the title in capitals only if it receives the text itself, not the macro.
\begingroup\edef\x{\endgroup\noexpand\title[Many small and a few large factors]{\unexpanded\expandafter{\papertitle}}}\x
\author{Emma Vine}
\email{emma.vine000@gmail.com}

\begin{abstract}
\input{sections/00-abstract}
\end{abstract}

\maketitle

\input{sections/01-introduction}
\input{sections/02-imported}
\input{sections/03-spectral}
\input{sections/04-typical}
\input{sections/05-random-hosts}
\input{sections/06-chains}
\input{sections/07-proof-a}
\input{sections/08-proof-b}
\input{sections/09-open}
\input{sections/declaration}

\bibliographystyle{alphaurl}
\bibliography{references}

\end{document}

%% file: macros.tex
\usepackage[T1]{fontenc}
\usepackage[utf8]{inputenc}
\usepackage{lmodern}
\usepackage{amsmath,amssymb,amsthm,mathtools}
\usepackage{booktabs,array,xcolor,float}
\usepackage[margin=1in]{geometry}
\usepackage{url}
\usepackage{microtype}
\usepackage[colorlinks=true,linkcolor=blue!50!black,citecolor=green!35!black,urlcolor=blue!50!black]{hyperref}

\theoremstyle{plain}
\newtheorem{maintheorem}{Theorem}

\newtheorem{maincorollary}[maintheorem]{Corollary}
\newtheorem{theorem}{Theorem}[section]
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{proposition}[theorem]{Proposition}

\theoremstyle{definition}
\newtheorem{definition}[theorem]{Definition}
\theoremstyle{remark}
\newtheorem{remark}[theorem]{Remark}
\numberwithin{equation}{section}

\allowdisplaybreaks[2]

\newcommand{\E}{\mathbb{E}}
\newcommand{\PP}{\mathbb{P}}
\newcommand{\U}{\mathbb{U}}
\newcommand{\Qlaw}{\mathbb{Q}}
\newcommand{\R}{\mathbb{R}}
\newcommand{\C}{\mathbb{C}}
\newcommand{\e}{\mathrm{e}}
\newcommand{\dif}{\mathrm{d}}
\newcommand{\eps}{\varepsilon}
\newcommand{\ind}{\mathbf{1}}
\newcommand{\T}{\mathsf{T}}
\newcommand{\TV}{d_{\mathrm{TV}}}
\newcommand{\KL}{D_{\mathrm{KL}}}
\DeclareMathOperator{\tr}{tr}
\DeclareMathOperator{\Ent}{H}
\newcommand{\abs}[1]{\lvert#1\rvert}
\newcommand{\norm}[1]{\lVert#1\rVert}

\newcommand{\dd}{\mathbf{d}}          % list of degrees
\newcommand{\Nr}{\mathcal{N}}         % number of regular graphs
\newcommand{\Asp}{\mathcal{A}_{\mathrm{sp}}}  % hosts with a large spectral norm
\newcommand{\Ib}{\mathcal{I}_{\flat}}  % family of Section 8
\newcommand{\Fa}{\mathcal{F}}          % family of Section 7

\newcommand{\leanstatus}{The main theorem, its corollary on the conjecture of Hasheminezhad and McKay, and the estimate for the number of $d$-factors of a regular graph with a spectral gap have been verified in Lean~4 with Mathlib, without any hypothesis; the last one is verified in a slightly weaker form, for adjacency norms at most $\sqrt N\log N$ on the vectors of zero sum instead of $2N^{3/4}$, and with relative error at most $N^{-1/10}$ instead of $\e^{2N^{-1/6}}-1$.}
\newcommand{\auditstatus}{The formalisation has been checked by a separate AI agent, which did not write it and also prepared the public version of the code: fresh compilation, comparison of the formal statements with the text, and all modules accepted one by one by \texttt{leanchecker}, an independent checker of Lean proofs. No human expert has reviewed the proofs or the article.}

\newcommand{\leanname}[1]{\texttt{\detokenize{#1}}}

%% file: sections/00-abstract.tex
Let $d_1,\dots,d_r$ be positive integers with $d_1+\dots+d_r=N-1$ and every $Nd_i$ even, and let $R(\mathbf d)$ be the number of partitions of the edges of $K_N$ into spanning regular subgraphs of degrees $d_1,\dots,d_r$, the subgraphs being numbered. Fix $\Delta\ge1$ and a function $\omega(N)=o(\log N)$. We prove that
\[
 R(\mathbf d)=\Phi(\mathbf d)\exp\Bigl(\frac1N\sum_{i=1}^r\Bigl(-\frac14+\frac1{12d_i}\Bigr)+o(1)\Bigr),
\]
where $\Phi(\mathbf d)$ is the explicit approximation of Hasheminezhad and McKay, uniformly over the lists in which every degree is at most $\Delta$ or at least $N/\omega(N)$, with any number of degrees of each kind (the large ones being fewer than $\omega(N)$), and over the lists in which at most two degrees are at least $N/\omega(N)$ and the other degrees larger than $\Delta$ add up to at most $\frac12N^{1/100}$. Our previous article proved this formula when at most two degrees exceed $\Delta$, or when the degrees exceeding $\Delta$, the largest one excepted, add up to at most $2N^{1/150}$. The new lists include three or more factors of linear degree together with an unbounded number of factors of bounded degree, and, besides at most two factors of large degree, factors of intermediate degrees of total degree up to $\frac12N^{1/100}$. When the number of factors is $o(N)$, the formula gives new cases of a conjecture of Hasheminezhad and McKay, for instance, for $N$ even, three factors of degree about $N/3$ and $k$ perfect matchings, for any $1\le k=o(N)$. The proof combines the entropy method and the estimates of our previous article for factors of bounded degree with a self-contained estimate, which may be of independent interest: the number of $d$-factors of an $s$-regular graph whose adjacency matrix has norm at most $2N^{3/4}$ on the vectors of zero sum is asymptotic to its predicted value when $d$ and $s-d$ are at least $N/\omega(N)$. It replaces, for our purposes, a theorem of Isaev, McKay, Southwell and Zhukovskii, which gives a sharper estimate but requires the codegrees of the graph to be of the order of those of a random graph. We also give an elementary upper bound for the number of $d$-factors of a regular graph in terms of its spectral gap. The proofs do not use the cumulant expansion of Isaev and McKay, which is a preprint, and no conditional result is included. \leanstatus{} \auditstatus{}

%% file: sections/01-introduction.tex
\section{Introduction}\label{sec:intro}

\subsection{The problem}\label{ss:problem}
Let $N\ge2$ and $D=N-1$. A list $\dd=(d_1,\dots,d_r)$ of positive integers is \emph{admissible} if
\begin{equation}\label{eq:admissible}
 d_1+\dots+d_r=D\qquad\text{and}\qquad Nd_i\ \text{is even for every } i .
\end{equation}
Let $R(\dd)$ be the number of lists $(G_1,\dots,G_r)$ of spanning subgraphs of the complete graph $K_N$ which partition its edges, with $G_i$ regular of degree $d_i$; the vertices are labelled and the factors are numbered. Put
\begin{equation}\label{eq:Phi}
 W(s)=\Bigl(\frac{s!}{s^{s/2}}\Bigr)^{N},\qquad c=\sqrt2\,\e^{1/4},\qquad \Phi(\dd)=c^{\,r-1}\,\frac{W(D)}{\prod_{i=1}^rW(d_i)},\qquad u(s)=-\frac14+\frac1{12s}.
\end{equation}
The quantity $\Phi(\dd)$ is the approximation proposed by Hasheminezhad and McKay \cite{HM}, written as in \cite[(1.2)]{B2}. Our previous article \cite{B2} proved
\begin{equation}\label{eq:main}
 R(\dd)=\Phi(\dd)\exp\Bigl(\frac1N\sum_{i=1}^ru(d_i)+o(1)\Bigr)
\end{equation}
for every fixed $\Delta\ge1$, uniformly over the admissible lists in which at most two degrees are larger than $\Delta$, whatever their values, and over the lists in which the degrees larger than $\Delta$, the largest one excepted, add up to at most $2N^{1/150}$ (Theorem~\ref{thm:B2main} below). It left open, in particular, the lists with three or more factors of large degree together with many factors of bounded degree \cite[Remark~3.12]{B2}. This article treats some of them.

\subsection{The result}\label{ss:result}
Throughout, $\omega:\mathbb N\to[1,\infty)$ is a function with $\omega(N)=o(\log N)$; it may be bounded. A degree is \emph{large} if it is at least $N/\omega(N)$, and \emph{small} if it is at most $\Delta$.

\begin{maintheorem}\label{thm:A}
Fix $\Delta\ge1$ and a function $\omega$ with $1\le\omega(N)=o(\log N)$. As $N\to\infty$, \eqref{eq:main} holds uniformly over the admissible lists $\dd$ that satisfy one of the following conditions:
\begin{enumerate}
\item[(a)] every degree is at most $\Delta$ or at least $N/\omega(N)$;
\item[(b)] at most two degrees are at least $N/\omega(N)$, and the degrees that lie in the interval $(\Delta,N/\omega(N))$ add up to at most $\frac12N^{1/100}$.
\end{enumerate}
The term $o(1)$ depends only on $\Delta$, on the function $\omega$ and on $N$.
\end{maintheorem}

In case (a) the number of small factors is arbitrary, from $0$ to about $N$, and so is the number of large factors, which is automatically less than $\omega(N)$; no condition is put on the largest degree. For instance, with $N$ even, (a) covers three factors of degrees differing by at most one together with $k$ perfect matchings, whenever $N-1-k\ge3N/\omega(N)+3$, and it covers $\lfloor\log\log N\rfloor$ factors of degree about $N/(2\log\log N)$ together with factors of degree~$2$ of total degree about $N/2$. In case (b) there may be no, one or two large factors, of any degrees at least $N/\omega(N)$, and the intermediate factors, of degrees in $(\Delta,N/\omega(N))$, may be up to $\frac12N^{1/100}/(\Delta+1)$ in number. The constant $\frac12$ is for convenience (Remark~\ref{rem:proof-b}).

The lists covered by Theorem~\ref{thm:A} and not by \cite[Theorem~A]{B2} are those that satisfy (a) or (b) and have at least three degrees larger than $\Delta$ which, the largest one excepted, add up to more than $2N^{1/150}$. In case (a) these are the lists with at least three large degrees and no intermediate one. In case (b) they include the lists with two large degrees and at least one intermediate degree, those with one large degree and at least two intermediate degrees adding up to more than $2N^{1/150}$, and those with no large degree and at least three intermediate degrees which, the largest one excepted, add up to more than $2N^{1/150}$. These lists belong to cases~($\alpha$), ($\beta$) and~($\gamma$) of \cite[Remark~3.12]{B2}; about case~($\gamma$) it is observed there that several factors of large degree that are not kept until the end of the argument require an estimate of the number of $d$-factors of a random regular graph when $d$ is large. Such an estimate is the main new ingredient here (Sections~\ref{sec:spectral}--\ref{sec:random}). Table~\ref{tab:regimes} in Section~\ref{ss:table} summarizes what is known.

As in \cite{B2}, the statement is asymptotic: no rate of convergence and no explicit range of $N$ is claimed.

\subsection{The conjecture of Hasheminezhad and McKay}\label{ss:HM}
In our notation, Conjecture~1.2 of \cite{HM} reads as follows, as recalled in \cite[Section~1.3]{B2}: if $\dd$ is admissible and $r=o(N)$, then $R(\dd)\sim\Phi(\dd)$, with no condition on the degrees. Since $u(s)\in[-\frac14,-\frac16]$ for $s\ge1$, the correction in \eqref{eq:main} satisfies $\abs{\frac1N\sum_iu(d_i)}\le r/(4N)$. Hence:

\begin{maincorollary}\label{cor:HM}
Fix $\Delta\ge1$, a function $\omega$ with $1\le\omega(N)=o(\log N)$, and a sequence $\tau_N\to0$. Uniformly over the admissible lists with $r\le\tau_NN$ that satisfy condition~(a) or~(b) of Theorem~\ref{thm:A},
\[
 R(\dd)=(1+o(1))\,\Phi(\dd).
\]
\end{maincorollary}

The cases of this conjecture known before, as listed in \cite[Section~1.3]{B2}, are: two factors \cite{MWdense,MW,LW}; the lists covered by Theorems~3.6 and~3.7 of \cite{HM}, which require that all factors but one have total degree $o(N^{1/3})$ (with a further condition), or that all factors but two, $d_0$ and $d_1$ in the notation of \cite{HM}, have total degree $O(N^{\eps})$ for a sufficiently small $\eps>0$, with $\min\{d_1,N-1-d_1\}\ge cN/\log N$ for a constant $c>\frac23$; perfect matchings together with one factor, by a theorem of McLeod \cite{McLeod}, as explained in \cite[Section~3]{HM}; three factors, two of them of degrees $d$ with $d\log N/N\to\infty$, by \cite[Theorem~1.7]{ISMZ}; any fixed number of factors, in \cite{RF}, conditionally on \cite[Theorem~1.2]{IM}; and the lists of \cite[Theorem~A]{B2} with $r=o(N)$. Corollary~\ref{cor:HM} adds, for example, the following lists.
\begin{itemize}
\item Three factors of degree about $N/3$ and $k$ perfect matchings ($N$ even), for every $1\le k=o(N)$; more generally, at least three large factors together with any number $k=o(N)$ of factors of degree at most $\Delta$. In \cite[Theorem~3.6]{HM} the total degree of all factors but one is at least $2N/\omega(N)$; \cite[Theorem~3.7]{HM} needs all factors but two to have small total degree; McLeod's theorem allows one factor besides the perfect matchings; \cite[Theorem~1.7]{ISMZ} concerns three factors; \cite{RF} is conditional and needs a bounded number of factors; and \cite{B2} allows at most two degrees larger than $\Delta$, apart from a set of total degree at most $2N^{1/150}$.
\item With $N$ even and $k=\lfloor N/\log N\rfloor$: $k$ perfect matchings, one factor of any degree $d'$ with $N^{1/200}\le d'\le\frac12N^{1/100}$, and two factors of degrees $\lfloor(D-k-d')/2\rfloor$ and $\lceil(D-k-d')/2\rceil$ (case (b) with $\Delta=1$). Theorem~3.7 of \cite{HM} needs the factors other than the two largest to have total degree $O(N^{\eps})$ for a small $\eps$, which fails since $k+d'\ge N/\log N$; \cite[Theorem~A]{B2} does not apply, since $d'\to\infty$ and the degrees larger than any fixed $\Delta$, the largest one excepted, add up to more than $N/3$; the other results fail for the reasons above. (For bounded $d'$, this list is covered by \cite[Theorem~A]{B2}.)
\item With $N$ even: $k$ perfect matchings with $N^{1/3}\le k=o(N)$, $m=\lfloor N^{1/200}\rfloor$ factors of degree $2\lfloor N^{1/300}\rfloor$, and one factor of the remaining degree (case (b) with $\Delta=1$ and one large factor). The factors other than the largest have total degree at least $N^{1/3}$, which excludes \cite[Theorems~3.6 and~3.7]{HM}; \cite[Theorem~A]{B2} does not apply, since at least three degrees exceed any fixed $\Delta$ and the intermediate degrees add up to about $2N^{1/120}>2N^{1/150}$; the other results fail for the reasons above.
\end{itemize}
If instead $k/N\to x\in(0,1)$ in the first example, Theorem~\ref{thm:A}(a) still applies, with $\omega$ constant, and gives $R(\dd)/\Phi(\dd)\to\e^{-x/6}$, since $u(1)=-\frac16$.

These statements of novelty rest on a search of arXiv (keywords, authors and recent listings), of the works citing the main references, and of a few other repositories of preprints. We did not consult MathSciNet, zbMATH, Google Scholar or MathOverflow, nor the published version of \cite{HM}. Not finding a result is not a proof that it is new.

\subsection{Factors of a regular graph with a spectral gap}\label{ss:C}
For an $s$-regular graph $H$ on $[N]$ and $1\le d\le s-1$, let $Z_d(H)$ be the number of $d$-factors of $H$ (spanning $d$-regular subgraphs), and let $\rho(H)$ be the norm of its adjacency matrix on the space $\ind^\perp$ of vectors with zero sum. Put
\[
 B(s,d)=c\,\frac{W(s)}{W(d)\,W(s-d)},\qquad X(H,d)=\frac{Z_d(H)}{B(s,d)},
\]
where $B(s,d)$ is the value of $Z_d(H)$ predicted by \eqref{eq:main}. The proof of Theorem~\ref{thm:A} rests on the following estimate, which may be of independent interest.

\begin{maintheorem}\label{thm:C}
Let $\omega$ be a function with $1\le\omega(N)=o(\log N)$. There is $N_0$, depending only on the function $\omega$, such that the following holds for $N\ge N_0$. Let $H$ be an $s$-regular graph on $[N]$ with $\rho(H)\le2N^{3/4}$, and let $d$ be an integer with $Nd$ even and $\min\{d,s-d\}\ge N/\omega(N)$. Then
\begin{equation}\label{eq:epsN}
 \abs{\log X(H,d)}\le\eps_N:=2N^{-1/6}.
\end{equation}
\end{maintheorem}

Theorem~\ref{thm:box} gives more: $Z_d(H)$ up to an error $O(N^{-1/5})$ in a main term made of a determinant and two Gaussian moments. A uniform random $s$-regular graph satisfies $\rho\le2N^{3/4}$ with probability at least $1-\e^{-N^{3/2}/5}$ (Lemma~\ref{lem:spectral-random}).

Isaev, McKay, Southwell and Zhukovskii \cite[Theorem~3.1]{ISMZ}, building on a general theorem of Gao, Isaev and McKay \cite{GIM}, proved the formula of Theorem~\ref{thm:box} with the sharper error $O(N^{-1/2+\eps})$. Their hosts are the regular graphs whose codegrees are all of order $s^2/N$, with no spectral assumption; in this respect their theorem, and that of \cite{GIM}, are more general. Theorem~\ref{thm:C} asks no condition on the codegrees.

We prove it because its hypotheses are those that the entropy argument provides (Section~\ref{sec:typical}), and because its proof is self-contained; a slightly weaker form of it has been verified in Lean (Section~\ref{ss:formal}). We have not searched the literature specifically for spectral versions of the theorem of \cite{ISMZ}.

\subsection{Summary of the known regimes}\label{ss:table}
For an admissible list, let $\ell$ be the number of large degrees and $\sigma$ the total degree of the factors of degree in $(\Delta,N/\omega(N))$, called \emph{intermediate}. The regimes are read along sequences of lists, for some fixed $\Delta$ and some function $\omega=o(\log N)$. A degree that stays bounded can be counted as small by increasing $\Delta$. Similarly, if some degrees $d_i$ satisfy $\min_id_i\log N/N\to\infty$ along the sequence, they can be counted as large by taking $\omega=N/\min_id_i=o(\log N)$. So the rows are read for the best choice of $\Delta$ and $\omega$, and the intermediate degrees that matter are those that tend to infinity and are $O(N/\log N)$ along a subsequence.

\begin{table}[ht]
\centering
\small
\renewcommand{\arraystretch}{1.25}
\begin{tabular}{>{\raggedright\arraybackslash}p{4.4cm}>{\raggedright\arraybackslash}p{2.1cm}>{\raggedright\arraybackslash}p{2.6cm}>{\raggedright\arraybackslash}p{2.2cm}>{\raggedright\arraybackslash}p{2.3cm}}
\toprule
Lists & Verified in Lean & Proved here & Conditional only & Open \\
\midrule
At most two degrees $>\Delta$; or the degrees $>\Delta$ other than the largest add up to $\le2N^{1/150}$ & yes, \cite[Theorem~A]{B2} & --- & --- & --- \\
Outside the first row, $\sigma=0$ (then $\ell\ge3$) & yes, Section~\ref{ss:formal} & yes, Theorem~\ref{thm:A}(a) & --- & --- \\
Outside the first row, $\ell\le2$, $0<\sigma\le\frac12N^{1/100}$ & yes, Section~\ref{ss:formal} & yes, Theorem~\ref{thm:A}(b) & --- & --- \\
Outside the first row, $\ell\ge3$, $0<\sigma\le\frac12N^{1/100}$ & no & no & $r$ bounded \cite{RF} & yes \\
Outside the first row, $\sigma>\frac12N^{1/100}$ & no & no & $r$ bounded \cite{RF} & yes \\
\bottomrule
\end{tabular}
\caption{Status of \eqref{eq:main} for the admissible lists. ``Proved here'' means proved in this article from \cite{B2} and classical facts. ``Conditional only'' refers to \cite{RF}, whose main theorem, for a fixed number of factors and all degrees, is conditional on \cite[Theorem~1.2]{IM}; for a bounded number of factors the correction in \eqref{eq:main} is $O(1/N)$. ``Open'' means not covered unconditionally by the results above, except that, for $r=o(N)$, some of these lists are covered by \cite[Theorems~3.6 and~3.7]{HM} or \cite[Theorem~1.7]{ISMZ} (Section~\ref{ss:HM}).}
\label{tab:regimes}
\end{table}

The open rows are discussed in Section~\ref{sec:open}. With three large factors and intermediate ones, the argument of Section~\ref{sec:proof-b} lacks a bound on the spectral norm of partial unions of factors. The proof of (b) extends up to $\sigma\le N^{1/100}-2b-2\Delta$ (Remark~\ref{rem:proof-b}); beyond $N^{1/100}$, the intermediate degrees, in the sense above, can neither be kept together until the end, since the second-moment estimate of \cite{B2} needs a total degree at most $N^{1/100}$, nor be removed one at a time, which is beyond both the local estimate of \cite{B2} and the range of Theorem~\ref{thm:C}.

\subsection{Ideas of the proof}\label{ss:ideas}
We follow the entropy method of \cite{B2}. The lower bound comes from a random process that builds a factorization by removing factors one at a time from a random regular graph, coupled with a sequence of uniform random regular graphs. The upper bound comes from the chain rule for the entropy of the uniform factorization, revealing the factors in a suitable order, and from a bound on the relative entropy of the unions of factors with respect to the uniform regular graphs of the same degree. The factors of bounded degree are handled by the local estimate of \cite{B2} (Theorem~\ref{thm:local}), as there.

The new ingredient concerns a factor of large degree. We need $\log X(H,d)\to0$ for a random $s$-regular graph $H$ when $s$, $d$ and $s-d$ are at least $N/\omega(N)$, with an error that can be summed over up to $2\omega(N)$ steps. We also need a bound on $\E_P\log X$ for laws $P$ of small relative entropy with respect to the uniform law. Two facts give this.
\begin{itemize}
\item Theorem~\ref{thm:C}: $\abs{\log X(H,d)}\le2N^{-1/6}$ whenever $\rho(H)\le2N^{3/4}$. Its proof (Section~\ref{sec:typical}) proceeds as follows.
\begin{itemize}
\item It writes $Z_d(H)$ as a Fourier integral and localises the integral near two points.
\item It passes to independent Gaussian coordinates. The cubic part of the phase is treated by an exact Hoeffding decomposition, and the quartic real part by the bounded-differences inequality.
\item It computes the resulting Gaussian moments and determinant from the spectrum of $H$.
\end{itemize}
\item The uniform $s$-regular graph has $\rho\le2N^{3/4}$ with probability at least $1-\e^{-N^{3/2}/5}$ (Lemma~\ref{lem:spectral-random}, a special case of \cite[Lemma~5.1]{RF}). This probability is close enough to $1$ to absorb the crude bound $X\le N^N$ (Lemma~\ref{lem:crude}) in the entropy argument, where an event $\mathcal A$ costs up to $(\KL+\log2)/\log(1/\mu(\mathcal A))$ times the bound on $\log X$.
\end{itemize}
With these estimates, the large factors can be removed one at a time in the lower bound, and revealed one at a time in the upper bound, like the small ones in \cite{B2}. This gives case (a). In case (b) the intermediate factors are grouped with a block of small factors into a list of total degree at most $N^{1/100}$, kept until the end of the argument and controlled by the second-moment estimate of \cite{B2} (Proposition~\ref{prop:blocks}), while the large factors are kept together on the other side: one large factor costs nothing, and two amount to a single large factor of a random regular graph; with no large factor, a second block takes their place, as in \cite{B2}.

The restriction to two large factors in (b) is discussed in Section~\ref{sec:open}. Section~\ref{sec:spectral} also gives an upper bound for $X(H,d)$ on every host with a spectral gap (Lemma~\ref{lem:UB}). It is not needed for Theorem~\ref{thm:A}, but it is used in the discussion of Section~\ref{sec:open}. It is elementary, and similar mean-field bounds may be known; we have not searched the literature for it specifically.

\subsection{Sources and verification}\label{ss:sources}
The proofs use the following results, stated in Section~\ref{sec:imported} in the form in which they are used, with the version read:
\begin{itemize}
\item from our previous article \cite{B2} (version~2): the telescoping identity, the local estimate for factors of bounded degree, the number of regular graphs, the number of lists of factors of small total degree, the second moment for such lists, and the main theorem;
\item classical facts on entropy, couplings, concentration and Stirling's formula.
\end{itemize}
A spectral estimate for random regular graphs, which is a special case of \cite[Lemma~5.1]{RF}, is proved again in Lemma~\ref{lem:spectral-random}. The proofs do not use the preprint \cite{IM}, on which the main theorem of \cite{RF} is conditional, nor any result of \cite{ISMZ} or \cite{GIM}, which we cite for comparison.

\leanstatus{} \auditstatus{} The details are in Section~\ref{ss:formal}.

The main theorem of \cite{B2} has been verified in Lean~4 with Mathlib, without any hypothesis \cite[Section~1.1]{B2}. The formal proof of Theorem~\ref{thm:A} uses formal versions of results of \cite{B2}, proved in its formalisation; the proofs written in this article rely on the written proofs of \cite{B2}.

%% file: sections/02-imported.tex
\section{Notation and the results we use}\label{sec:imported}

\subsection{Notation}\label{ss:notation}
Throughout, $\Delta\ge1$ and the function $\omega$ are fixed, $N\to\infty$, $D=N-1$ and $b=\lfloor N^{1/200}\rfloor$. We write $\omega$ for $\omega(N)$. Unless stated otherwise, constants and terms $o(1)$ depend only on $\Delta$, on the function $\omega$ and on $N$.

A $j$-regular simple graph on $[N]$ exists if and only if $0\le j\le D$ and $Nj$ is even; for such $j$, $\mu_j$ is the uniform law on these graphs and $\Nr_j$ their number. The map $H\mapsto K_N\setminus H$ sends $\mu_j$ to $\mu_{D-j}$. For a graph $G$, $Z_a(G)$ is the number of $a$-factors of $G$ (spanning $a$-regular subgraphs). For $1\le a\le j-1$ put
\begin{equation}\label{eq:B}
 B(j,a)=c\,\frac{W(j)}{W(a)\,W(j-a)},\qquad X_{j,a}(G)=\frac{Z_a(G)}{B(j,a)\,\e^{u(a)/N}},
\end{equation}
as in \cite[(3.1)]{B2}. For an $s$-regular graph $H$ and $1\le d\le s-1$ we also write
\begin{equation}\label{eq:XHd}
 X(H,d)=\frac{Z_d(H)}{B(s,d)}=\e^{u(d)/N}X_{s,d}(H),\qquad \lambda=\frac ds,\qquad \Lambda=\lambda(1-\lambda),
\end{equation}
and $h(\lambda)=-\lambda\log\lambda-(1-\lambda)\log(1-\lambda)$. Since $W(s)/(W(d)W(s-d))=\binom sd^N\bigl(\lambda^\lambda(1-\lambda)^{1-\lambda}\bigr)^{sN/2}$,
\begin{equation}\label{eq:Bentropy}
 B(s,d)=c\,\binom sd^{N}\e^{-sNh(\lambda)/2}.
\end{equation}
The adjacency matrix $A_H$ of an $s$-regular graph $H$ has the eigenvalue $s$ on the vector $\ind$; its other eigenvalues, on $\ind^\perp$, are $\mu_2,\dots,\mu_N$, and $\rho(H)=\max_{i\ge2}\abs{\mu_i}$ is the norm of $A_H$ on $\ind^\perp$. The \emph{codegree} of two distinct vertices is their number of common neighbours.

Let $\dd=(d_1,\dots,d_r)$ be admissible; its \emph{colours} are the elements of $[r]$. For $S\subset[r]$ put $s_S=\sum_{i\in S}d_i$ and
\[
 \Phi_{s_S}(S)=c^{\,|S|-1}\,\frac{W(s_S)}{\prod_{i\in S}W(d_i)},
\]
so that $\Phi(\dd)=\Phi_D([r])$, $\Phi_{d_i}(\{i\})=1$ and $\Phi_s(\{i,i'\})=B(s,d_i)$ for $s=d_i+d_{i'}$. For an $s_S$-regular graph $H$, $T_S(H)$ is the number of lists $(H_i)_{i\in S}$ of edge-disjoint spanning subgraphs of $H$ with union $H$ and $H_i$ regular of degree $d_i$, and $f_S(H)=T_S(H)/\Phi_{s_S}(S)$. For a factorization $(G_1,\dots,G_r)$ and $J\subset[r]$, $G_J=\bigcup_{i\in J}G_i$ is $s_J$-regular. We put
\[
 R_0=\Phi(\dd)\exp\Bigl(\frac1N\sum_{i=1}^ru(d_i)\Bigr),
\]
and, when $R(\dd)>0$, we let $\U$ be the uniform law on the factorizations of type $\dd$ and put
\[
 v=\log\frac{R(\dd)}{R_0},\qquad D_I=\KL\bigl(\mathcal L_\U(G_I)\,\Vert\,\mu_{s_I}\bigr)\quad(I\subset[r],\ 1\le s_I\le D-1),
\]
where $\mathcal L_\U(G_I)$ is the law of $G_I$ under $\U$ and $\KL$ is the relative entropy. Since complementation sends $\mu_{s}$ to $\mu_{D-s}$ and $G_I$ to $G_{[r]\setminus I}$, we have $D_I=D_{[r]\setminus I}$. Note that $\abs{u(s)}\le\frac14$ for every $s\ge1$.

\subsection{Results of the previous article}\label{ss:B2}
We use the following results of \cite{B2} (version~2), with the numbering of that version. We write $\epsilon_0$ and $\omega_0$ for the absolute constants called $\epsilon$ and $\omega$ in \cite{B2}, to avoid a clash with our function $\omega$, and $p_j=j^{1+\epsilon_0}$ for the exponent called $\lambda(j)$ there.

\begin{lemma}[{\cite[Lemma~3.1]{B2}}]\label{lem:telescope}
Let $S\subset J\subset[r]$ and $J\setminus S=\{i_1,\dots,i_m\}$. Put $j_0=s_J$ and $j_t=j_{t-1}-d_{i_t}$, so that $j_m=s_S$. Then
\[
 \prod_{t=1}^mB(j_{t-1},d_{i_t})\cdot\Phi_{s_S}(S)=\Phi_{s_J}(J),\qquad B(D,s_J)\,\Phi_{s_J}(J)\,\Phi_{D-s_J}([r]\setminus J)=\Phi(\dd).
\]
\end{lemma}

Both identities follow from the definitions by cancellation; the powers of $c$ add up correctly because $B$ carries one factor $c$.

\begin{theorem}[local estimate, {\cite[Theorem~3.2]{B2}}]\label{thm:local}
There are absolute constants $0<\epsilon_0<\omega_0<\frac14$, and constants $C$ and $N_0$ depending only on $\Delta$, such that for $N\ge N_0$, all $b\le j\le D$ and all $1\le a\le\Delta$ with $Nj$ and $Na$ even, the variable $X=X_{j,a}$ satisfies
\[
 \E_{\mu_j}\abs{X-1}\le C\,j^{-1-\omega_0},\qquad \E_{\mu_j}X^{p_j}\le1+C\,p_j\,j^{-1-\omega_0},\qquad p_j=j^{1+\epsilon_0}.
\]
\end{theorem}

\begin{proposition}[number of regular graphs, {\cite[Proposition~3.3]{B2}}]\label{prop:regular}
Uniformly for $1\le s\le D-1$ with $Ns$ even, $\Nr_s=(1+o(1))\,B(D,s)$.
\end{proposition}

\begin{proposition}[lists of small total degree, {\cite[Proposition~3.4]{B2}}]\label{prop:smalllists}
Uniformly over $s\le N^{1/10}$ and lists $(a_1,\dots,a_m)$ of positive integers with $a_1+\dots+a_m=s$ and every $Na_i$ even, the number of lists of edge-disjoint spanning subgraphs of $K_N$ of degrees $a_1,\dots,a_m$ is
\[
 (1+o(1))\,B(D,s)\,c^{\,m-1}\frac{W(s)}{\prod_iW(a_i)}.
\]
\end{proposition}

For a set $S$ of colours with $s_S\le N^{1/10}$, this number is $(1+o(1))B(D,s_S)\Phi_{s_S}(S)$, and the law of $G_S$ under the uniform law on such lists has density $f_S/\E_{\mu_{s_S}}f_S$ with respect to $\mu_{s_S}$.

\begin{proposition}[second moment, {\cite[Proposition~3.5]{B2}}]\label{prop:blocks}
The colours below may have any degrees; only their total is bounded.
\begin{enumerate}
\item Uniformly over the admissible lists and the sets $S$ of their colours with $b\le s_S\le N^{1/100}$: $\E_{\mu_{s_S}}f_S^2=1+o(1)$ and $\E_{\mu_{s_S}}\abs{f_S-1}=o(1)$.
\item Let $S_1,S_2$ be disjoint sets of colours with $s_{S_1},s_{S_2}\ge b$ and $s_{S_1}+s_{S_2}\le N^{1/100}$, and let $\Qlaw$ be the uniform law on the lists of edge-disjoint factors of the colours of $S_1\cup S_2$ in $K_N$. Then $\E_\Qlaw\bigl(f_{S_1}(G_{S_1})f_{S_2}(G_{S_2})\bigr)=1+o(1)$, uniformly.
\end{enumerate}
\end{proposition}

\begin{theorem}[{\cite[Theorem~A]{B2}}]\label{thm:B2main}
Fix $\Delta\ge1$. As $N\to\infty$, \eqref{eq:main} holds uniformly over the admissible lists that satisfy one of the following conditions: (i) at most two degrees are larger than $\Delta$, whatever their values; (ii) the degrees larger than $\Delta$, the largest one excepted, add up to at most $2N^{1/150}$. The term $o(1)$ depends only on $\Delta$ and $N$.
\end{theorem}

Theorem~\ref{thm:B2main} is the result verified in Lean in \cite[Section~1.1]{B2}: the statement is \leanname{MixedDegree.TheoremMain}, and its proof is \leanname{MixedDegree.theoremMain}. The formal proof of Theorem~\ref{thm:A} (Section~\ref{ss:formal}) uses formal versions of the other results above, proved in the formalisation of \cite{B2}; their formal statements may differ in details from the statements above, and the proofs written in this article rely on the written proofs of \cite{B2}.

\subsection{Classical facts}\label{ss:classical}
We use the following facts, stated without proof when they are textbook material.

\emph{Entropy} \cite[Lemma~A.8]{B2}. For random variables with finitely many values, $\Ent(X,Y)=\Ent(X)+\Ent(Y\mid X)$ and $\Ent(Y\mid X)\le\E\log\abs{\operatorname{supp}(Y\mid X)}$, where $\operatorname{supp}(Y\mid X)$ is the support of the conditional law of $Y$ given $X$. If $\mu$ is the uniform law on a finite set $\Omega$ and $P$ a law on $\Omega$, then $\Ent(P)=\log\abs\Omega-\KL(P\Vert\mu)$.

\emph{Maximal coupling} \cite[Lemma~A.6]{B2}. For two laws $P,Q$ on a finite set there is a pair $(X,Y)$ with laws $P$ and $Q$ and $\PP(X\ne Y)=\TV(P,Q)=\frac12\sum_\omega\abs{P(\omega)-Q(\omega)}$. Consequently, given a random variable $Y$ with law $Q$, one can construct, with additional randomness, a variable $X$ with law $P$ such that $\PP(X\ne Y)=\TV(P,Q)$.

\emph{Hoeffding's inequality} \cite[Lemma~A.1]{B2}. If $X_1,\dots,X_n$ are independent, $X_i\in[a_i,a_i+c_i]$, and $S=\sum_i(X_i-\E X_i)$, then $\PP(\abs S\ge t)\le2\exp(-2t^2/\sum_ic_i^2)$.

\emph{Hoeffding's lemma.} If a real random variable $X$ has $\E X=0$ and takes values in an interval of length $c$, then $\E\e^{tX}\le\e^{t^2c^2/8}$ for every real $t$. Hoeffding's inequality above follows from it.

\emph{Nets} \cite[Lemma~A.3]{B2}. The unit sphere of $\R^N$ contains a set $\mathcal X$ of at most $9^N$ points such that every unit vector is at distance at most $\frac14$ from $\mathcal X$. For a real symmetric matrix $M$, if $x$ is a unit vector with $\abs{x^\T Mx}=\norm M$ and $y\in\mathcal X$ with $\norm{x-y}\le\frac14$, then $\abs{x^\T Mx-y^\T My}\le\abs{(x-y)^\T Mx}+\abs{y^\T M(x-y)}\le\frac12\norm M$; hence $\norm M\le2\max_{y\in\mathcal X}\abs{y^\T My}$.

\emph{Mode of the binomial law} \cite[Lemma~A.4]{B2}. If $m=np$ is an integer, $0<p<1$, then $\binom nm p^m(1-p)^{n-m}\ge\frac1{n+1}$. Also $\binom nm\le\e^{nh(m/n)}$ for $0\le m\le n$, since $\binom nmp^m(1-p)^{n-m}\le1$ with $p=m/n$.

\emph{Stirling's formula.} For $m\ge1$, $\log m!=m\log m-m+\frac12\log(2\pi m)+r_m$ with $\frac1{12m}-\frac1{360m^3}<r_m<\frac1{12m}$.

The next two inequalities are elementary; we include their proofs.

\begin{lemma}\label{lem:KL}
Let $P\ll Q$ be laws on a finite set.
\begin{enumerate}
\item If $g\ge0$ and $g>0$ $P$-almost surely, then $\E_P\log g\le\KL(P\Vert Q)+\log\E_Qg$.
\item For every event $\mathcal A$ with $0<Q(\mathcal A)<1$, $P(\mathcal A)\le\bigl(\KL(P\Vert Q)+\log2\bigr)/\log\bigl(1/Q(\mathcal A)\bigr)$.
\item If $P$ has the density $g/\E_Qg$ with respect to $Q$, where $g\ge0$ and $m=\E_Qg>0$, then $\TV(P,Q)=\frac12\E_Q\abs{g/m-1}\le\E_Q\abs{g-1}/m$.
\end{enumerate}
\end{lemma}

\begin{proof}
(1) This is \cite[Lemma~3.7]{B2}: by Jensen's inequality under $P$, $\E_P\log(g\,\dif Q/\dif P)\le\log\E_P(g\,\dif Q/\dif P)\le\log\E_Qg$.
(2) Put $p=P(\mathcal A)$ and $q=Q(\mathcal A)$. By the data-processing inequality applied to the indicator of $\mathcal A$,
\[
 \KL(P\Vert Q)\ge p\log\frac pq+(1-p)\log\frac{1-p}{1-q}\ge p\log\frac1q+p\log p+(1-p)\log(1-p)\ge p\log\frac1q-\log2 .
\]
(3) $\frac12\E_Q\abs{g/m-1}=\frac1{2m}\E_Q\abs{g-m}\le\frac1{2m}\bigl(\E_Q\abs{g-1}+\abs{1-m}\bigr)\le\E_Q\abs{g-1}/m$, since $\abs{1-m}\le\E_Q\abs{g-1}$.
\end{proof}

%% file: sections/03-spectral.tex
\section{An upper bound from the spectral gap}\label{sec:spectral}

\emph{Purpose and idea.} This section gives two upper bounds for $X(H,d)$ that hold on every host. The crude bound of Lemma~\ref{lem:crude} is used in Section~\ref{sec:random}, on the rare hosts without a spectral gap. Lemma~\ref{lem:UB} bounds $X(H,d)$ on every host with a spectral gap, and for every $d$. It is not needed for Theorem~\ref{thm:A}, since Theorem~\ref{thm:C} asks no condition on the codegrees; we keep it because it is used in the discussion of Section~\ref{sec:open}, and because it may be of independent interest. Its proof writes $Z_d(H)$ as a Fourier integral over the torus $[-\pi,\pi]^N$. Bounding the quadratic form of $A_H$ on $\ind^\perp$ by $\rho$ (a mean-field bound) leaves an integrand that depends on $\theta$ only through the mean $m$ of the numbers $\e^{\mathrm i\theta_v}$. A Gaussian linearisation of $\abs m^2$ turns the integral into a one-dimensional integral of a power of the Bessel function $I_0$, which Laplace's method evaluates; Stirling's formula then compares the result with $B(s,d)$.

\begin{lemma}\label{lem:UB}
Let $H$ be an $s$-regular graph on $[N]$ with $\rho=\rho(H)\le s/2$, let $1\le d\le s-1$ with $Nd$ even, $\Lambda=\frac ds(1-\frac ds)$, and assume that $\kappa=\Lambda(s-\rho)\ge40$. Then
\[
 X(H,d)\le3\sqrt{\kappa N}\,\exp\Bigl(\frac{N\rho}s+\frac{4N}\kappa\Bigr).
\]
\end{lemma}

The bound is useful when $\rho$ is much smaller than $s$; for a uniform random regular graph of degree at least $N/\omega$, Lemma~\ref{lem:spectral-random} below gives $\rho\le2N^{3/4}$ with very high probability, and the bound is then $\e^{O(\omega N^{3/4})}$. We use it only for $\rho\le2N^{3/4}$.

\begin{proof}
Put $\lambda=d/s$ and $E=E(H)$.

\emph{Step 1: Fourier representation.} For $\theta\in[-\pi,\pi]^N$ write $z_v=\e^{\mathrm i\theta_v}$. Expanding the product, the coefficient of $\prod_vz_v^d$ in $\prod_{uv\in E}\bigl((1-\lambda)+\lambda z_uz_v\bigr)$ is $\lambda^{dN/2}(1-\lambda)^{(s-d)N/2}Z_d(H)=\e^{-sNh(\lambda)/2}Z_d(H)$, because a $d$-factor has $dN/2$ edges. Since $\sum_{uv\in E}(\theta_u+\theta_v)=s\sum_v\theta_v$, the factor $\e^{-\mathrm id\sum_v\theta_v}$ that extracts this coefficient is $\prod_{uv\in E}\e^{-\mathrm i\lambda(\theta_u+\theta_v)}$, and
\[
 Z_d(H)=\e^{sNh(\lambda)/2}\,(2\pi)^{-N}\int_{[-\pi,\pi]^N}\prod_{uv\in E}\phi(\theta_u+\theta_v)\,\dif\theta,\qquad \phi(t)=\bigl(1-\lambda+\lambda\e^{\mathrm it}\bigr)\e^{-\mathrm i\lambda t}.
\]
Here $\abs{\phi(t)}^2=1-2\Lambda(1-\cos t)\le\exp\bigl(-2\Lambda(1-\cos t)\bigr)$.

\emph{Step 2: a mean-field bound.} Let $m=\frac1N\sum_vz_v$ and $A=A_H=\frac sNJ+R$, where $J$ is the all-ones matrix; then $R$ is symmetric, $R\ind=0$ and $\norm R=\rho$. With $z=(z_v)$ and the bilinear form $z^\T Az=\sum_{u,v}A_{uv}z_uz_v$,
\[
 \sum_{uv\in E}\cos(\theta_u+\theta_v)=\operatorname{Re}\tfrac12z^\T Az=\tfrac12\operatorname{Re}\bigl(sNm^2\bigr)+\tfrac12\operatorname{Re}\bigl(z^\T Rz\bigr).
\]
Put $w=z-m\ind$, so that $\ind^\T w=0$ and $z^\T Rz=w^\T Rw$. Writing $R=\sum_i\mu_iq_iq_i^\T$ with real orthonormal eigenvectors $q_i\perp\ind$ and $\abs{\mu_i}\le\rho$, we get $\abs{w^\T Rw}\le\sum_i\abs{\mu_i}\abs{q_i^\T w}^2\le\rho\sum_v\abs{w_v}^2=\rho N(1-\abs m^2)$. Since $\operatorname{Re}(m^2)\le\abs m^2$,
\[
 \sum_{uv\in E}\bigl(1-\cos(\theta_u+\theta_v)\bigr)\ge\frac{sN}2-\frac{sN}2\abs m^2-\frac{\rho N}2(1-\abs m^2)=\frac{(s-\rho)N}2(1-\abs m^2),
\]
and therefore
\[
 \prod_{uv\in E}\abs{\phi(\theta_u+\theta_v)}\le\exp\Bigl(-\frac{\kappa N}2\bigl(1-\abs{m}^2\bigr)\Bigr).
\]
Hence $X(H,d)\le\e^{sNh(\lambda)/2}V/B(s,d)$, where
\[
 V=(2\pi)^{-N}\int_{[-\pi,\pi]^N}\exp\Bigl(-\frac{\kappa N}2\bigl(1-\abs{m(\theta)}^2\bigr)\Bigr)\dif\theta .
\]

\emph{Step 3: linearisation.} Let $\zeta$ be a standard complex Gaussian variable, with density $\pi^{-1}\e^{-\abs\zeta^2}$ on $\C$. For $a\in\C$, $\operatorname{Re}(\bar\zeta a)$ is a centred Gaussian variable of variance $\abs a^2/2$, so $\E\exp\bigl(2\operatorname{Re}(\bar\zeta a)\bigr)=\e^{\abs a^2}$. With $a=\sqrt{\kappa N/2}\,m$ and $\alpha=\sqrt{2\kappa/N}$ this gives $\e^{\kappa N\abs m^2/2}=\E\exp\bigl(\alpha\sum_v\operatorname{Re}(\bar\zeta z_v)\bigr)$. By Fubini's theorem and $(2\pi)^{-1}\int_{-\pi}^\pi\e^{x\cos\theta}\dif\theta=I_0(x)$, where $I_0$ is the modified Bessel function,
\[
 V=\e^{-\kappa N/2}\,\E\,I_0(\alpha\abs\zeta)^N=\e^{-\kappa N/2}\int_0^\infty2r\e^{-r^2}I_0(\alpha r)^N\dif r,
\]
since $\abs\zeta^2$ has the exponential law of mean $1$.

\emph{Step 4: a bound on $I_0$.} For $x>0$,
\begin{equation}\label{eq:bessel}
 \e^{-x}I_0(x)\le(2\pi x)^{-1/2}\bigl(1+x^{-1}\bigr),\qquad\text{and always }I_0(x)\le\e^x.
\end{equation}
Indeed, substituting $\tau=1-\cos\theta$, $\e^{-x}I_0(x)=\frac1\pi\int_0^\pi\e^{-x(1-\cos\theta)}\dif\theta=\frac1\pi\int_0^2\e^{-x\tau}\frac{\dif\tau}{\sqrt{\tau(2-\tau)}}$. On $[1,2]$ we bound $\e^{-x\tau}\le\e^{-x}$ and use $\int_1^2\frac{\dif\tau}{\sqrt{\tau(2-\tau)}}=\frac\pi2$. On $[0,1]$, the convexity of $y\mapsto(1-y)^{-1/2}$ on $[0,\frac12]$ gives $(2-\tau)^{-1/2}\le2^{-1/2}\bigl(1+(\sqrt2-1)\tau\bigr)$. Hence
\[
 \e^{-x}I_0(x)\le\frac1{\pi\sqrt2}\int_0^\infty\e^{-x\tau}\bigl(\tau^{-1/2}+(\sqrt2-1)\tau^{1/2}\bigr)\dif\tau+\frac{\e^{-x}}2=(2\pi x)^{-1/2}\Bigl(1+\frac{\sqrt2-1}{2x}\Bigr)+\frac{\e^{-x}}2 .
\]
Finally $\frac12\e^{-x}\le(2\pi x)^{-1/2}x^{-1}\bigl(1-\frac{\sqrt2-1}2\bigr)$, because $x^{3/2}\e^{-x}\le(3/2)^{3/2}\e^{-3/2}<0.42$ and $\frac2{\sqrt{2\pi}}\bigl(1-\frac{\sqrt2-1}2\bigr)>0.63$.

\emph{Step 5: Laplace's method.} Put $r_*=\sqrt{\kappa N/2}$, so that $\alpha N=2r_*$, $\alpha r_*=\kappa$ and $\e^{-\kappa N/2}=\e^{-r_*^2}$.

On $[0,r_*/2]$ we use $I_0(\alpha r)\le\e^{\alpha r}$: the integrand is at most $2r\exp(-r_*^2-r^2+2r_*r)=2r\exp(-(r_*-r)^2)\le2r\e^{-r_*^2/4}$, and this part of $V$ is at most $\frac{r_*^2}4\e^{-r_*^2/4}=\frac{\kappa N}8\e^{-\kappa N/8}$.

On $[r_*/2,\infty)$ we have $\alpha r\ge\kappa/2\ge20$, and \eqref{eq:bessel} gives $I_0(\alpha r)^N\le\e^{N\alpha r}(2\pi\alpha r)^{-N/2}\e^{2N/\kappa}$. So this part of $V$ is at most
\[
 2\,\e^{2N/\kappa}(2\pi\alpha)^{-N/2}\e^{-r_*^2}\int_{r_*/2}^\infty\e^{g(r)}\dif r,\qquad g(r)=-r^2+2r_*r+\Bigl(1-\frac N2\Bigr)\log r .
\]
For $r\ge r_*/2$, $g''(r)=-2+(\frac N2-1)r^{-2}\le-2+2N/r_*^2=-2+4/\kappa\le-1.9$. Moreover $g'(r_*/2)=r_*-(N-2)/r_*>0$, since $r_*^2=\kappa N/2>N$, and $g'(r_*)<0$; so $g$ has a unique maximum $\hat r$ on $[r_*/2,\infty)$, with $r_*/2<\hat r<r_*$ and $2(r_*-\hat r)=(\frac N2-1)/\hat r\le N/r_*$. Hence $\hat r\ge r_*(1-N/(2r_*^2))=r_*(1-1/\kappa)$ and $\log\hat r\ge\log r_*-2/\kappa$, which gives
\[
 g(\hat r)=r_*^2-(r_*-\hat r)^2-\Bigl(\frac N2-1\Bigr)\log\hat r\le r_*^2-\Bigl(\frac N2-1\Bigr)\log r_*+\frac N\kappa .
\]
As $g(r)\le g(\hat r)-0.95(r-\hat r)^2$ on $[r_*/2,\infty)$, the integral is at most $\sqrt{\pi/0.95}\,\e^{g(\hat r)}$, and this part of $V$ is at most
\[
 2\sqrt{\pi/0.95}\;r_*\,\e^{3N/\kappa}(2\pi\alpha r_*)^{-N/2}\le3.7\,r_*\,\e^{3N/\kappa}(2\pi\kappa)^{-N/2}\le2.62\sqrt{\kappa N}\,\e^{3N/\kappa}(2\pi\kappa)^{-N/2}.
\]
For the first part, put $f(\kappa)=\frac\kappa8-\frac12\log(2\pi\kappa)$, which is increasing for $\kappa\ge4$, with $f(40)>2.2$. Then
\[
 \frac{\kappa N}8\e^{-\kappa N/8}(2\pi\kappa)^{N/2}=\sqrt{\kappa N}\cdot\frac{\sqrt{\kappa N}}8\e^{-Nf(\kappa)}\le\sqrt{\kappa N}\cdot\frac{\sqrt{2\pi}\,\kappa\,\e^{-\kappa/8}}8\cdot\sqrt N\e^{-(N-1)f(\kappa)}\le0.1\sqrt{\kappa N},
\]
since $\sqrt{\kappa}\,\e^{-f(\kappa)}=\sqrt{2\pi}\,\kappa\e^{-\kappa/8}\le\sqrt{2\pi}\cdot40\e^{-5}<0.7$ for $\kappa\ge40$, and $\sqrt N\e^{-2.2(N-1)}\le1$. Altogether
\begin{equation}\label{eq:Vbound}
 V\le2.75\sqrt{\kappa N}\,\e^{3N/\kappa}(2\pi\kappa)^{-N/2}.
\end{equation}

\emph{Step 6: comparison with $B(s,d)$.} By Stirling's formula with $0<r_m<\frac1{12m}$,
\[
 \log\binom sd\ge s\,h(\lambda)-\frac12\log(2\pi\Lambda s)-\frac1{12d}-\frac1{12(s-d)}=s\,h(\lambda)-\frac12\log(2\pi\Lambda s)-\frac1{12\Lambda s},
\]
so that, by \eqref{eq:Bentropy}, $B(s,d)\ge c\,\e^{sNh(\lambda)/2}(2\pi\Lambda s)^{-N/2}\e^{-N/(12\Lambda s)}$. With \eqref{eq:Vbound},
\[
 X(H,d)\le\frac{2.75}{c}\sqrt{\kappa N}\,\e^{3N/\kappa}\Bigl(\frac{\Lambda s}\kappa\Bigr)^{N/2}\e^{N/(12\Lambda s)} .
\]
Now $\Lambda s/\kappa=(1-\rho/s)^{-1}\le\e^{2\rho/s}$ since $\rho/s\le\frac12$, $N/(12\Lambda s)\le N/(12\kappa)$, and $2.75/c<1.6\le3$. This proves the lemma.
\end{proof}

We also use the following crude bound, valid for every host.

\begin{lemma}\label{lem:crude}
For every $s$-regular graph $H$ on $[N]$ and $1\le d\le s-1$ with $Nd$ even, $X(H,d)\le(s+1)^N/c\le N^N$.
\end{lemma}

\begin{proof}
A $d$-factor of $H$ is a set of $dN/2$ of its $sN/2$ edges, so $Z_d(H)\le\binom{sN/2}{dN/2}\le\e^{sNh(\lambda)/2}$. By \eqref{eq:Bentropy} and the mode of the binomial law, $B(s,d)=c\bigl(\binom sd\lambda^d(1-\lambda)^{s-d}\bigr)^N\e^{sNh(\lambda)/2}\ge c(s+1)^{-N}\e^{sNh(\lambda)/2}$; indeed $\binom sd\lambda^d(1-\lambda)^{s-d}=\binom sd\e^{-sh(\lambda)}$. As $c>1$ and $s+1\le N$, the lemma follows.
\end{proof}

%% file: sections/04-typical.tex
\section{Factors of a regular graph with a spectral gap}\label{sec:typical}

\emph{Purpose and idea.} This section proves Theorem~\ref{thm:C}. Theorem~\ref{thm:box} below gives $Z_d(H)$ up to an absolute error $\frac12N^{-1/5}$ in the factor $\e^\Xi$, and Lemma~\ref{lem:box-compare} compares the main term with $B(s,d)$.

Isaev, McKay, Southwell and Zhukovskii \cite[Theorem~3.1]{ISMZ}, building on a general theorem of Gao, Isaev and McKay \cite{GIM} on spanning subgraphs with given degrees of dense graphs, proved the formula of Theorem~\ref{thm:box} with the sharper error $O(N^{-1/2+\eps})$, for every fixed $\eps>0$. Their theorem applies when $\Lambda s\log N/N\to\infty$, which holds in our range, and to the regular hosts whose codegrees all lie between $\gamma s^2/N$ and $s^2/(\gamma N)$ for a fixed $\gamma\in(0,1)$, without any spectral assumption. The theorem of \cite{GIM} is more general still. Our hypotheses are of another kind: we ask nothing of the codegrees, but we require $\rho(H)\le2N^{3/4}$.

These are the hypotheses that the entropy argument provides. A uniform random regular graph satisfies $\rho\le2N^{3/4}$ with probability at least $1-\e^{-N^{3/2}/5}$ (Lemma~\ref{lem:spectral-random}); this bound absorbs the crude bound $X\le N^N$ of Lemma~\ref{lem:crude}. The known bound for the codegree condition is weaker: by \cite[Lemma~3.8]{ISMZ}, it fails with probability at most $\e^{-f(N)}$ for some $f$ with $f(N)\log^6N/N\to\infty$, which does not absorb $N^N$.

We give a self-contained proof. A slightly weaker form of Theorem~\ref{thm:C}, proved along the same lines, has been verified in Lean: hosts with $\rho\le\sqrt N\log N$, other explicit constants, and the error $N^{-1/10}$ (Section~\ref{ss:formal}).
\begin{itemize}
\item The first steps are standard: Fourier inversion, localisation near the two points where the integrand has modulus $1$, and comparison with a Gaussian integral.
\item In the central region, the cubic term of the phase has variance of order $N/(\Lambda s)$, which may tend to infinity with $\omega$. We pass to independent Gaussian coordinates. We treat the phase by an exact Hoeffding decomposition and a one-variable estimate, and the real quartic part by the bounded-differences inequality on a product box.
\item Since the main term is at least $\e^{-1.7\omega}=N^{-o(1)}$, absolute errors $N^{-c}$ suffice.
\end{itemize}

\emph{Notation and standing assumptions.} Throughout this section, $N\ge N_0$, where $N_0$ depends only on the function $\omega$; ``for $N$ large'' has the same meaning. Let $H$ be an $s$-regular graph on $[N]$ with $\rho=\rho(H)\le2N^{3/4}$, and let $d$ be an integer with $Nd$ even and $\min\{d,s-d\}\ge N/\omega$. Let $\lambda$, $\Lambda$ and $h$ be as in Section~\ref{ss:notation}. We write:
\begin{itemize}
\item $E=E(H)$ and $A=A_H$;
\item $Q=sI+A$, $L=sI-A$, $\Pi=J/N$ and $R=A-\frac sNJ$, so that $\norm R=\rho$;
\item $\mathsf B$ for the $E\times[N]$ incidence matrix, whose row $b_e$ is $\mathbf e_u+\mathbf e_v$ for $e=uv$, so that $\mathsf B^\T\mathsf B=Q$;
\item $P=\mathsf BQ^{-1}\mathsf B^\T$, $p_e=P_{ee}$, and
\[
 S_1=\sum_ep_e^2,\qquad S_2=\sum_{e,f}p_ep_fP_{ef},\qquad S_3=\sum_{e,f}P_{ef}^3;
\]
\item $\phi(t)=(1-\lambda+\lambda\e^{it})\e^{-i\lambda t}$, $c_3=\Lambda(1-2\lambda)/6$ and $c_4=\Lambda(1-6\Lambda)/24$;
\item $G_Q=\int_{\R^N}\e^{-\frac\Lambda2\theta^\T Q\theta}\dif\theta=(2\pi/\Lambda)^{N/2}(\det Q)^{-1/2}$;
\item $\Xi=\frac{1-6\Lambda}{8\Lambda}S_1-\frac{1-4\Lambda}{24\Lambda}(3S_2+2S_3)$.
\end{itemize}
As $s\ge2N/\omega$, we have $\Lambda s=d(s-d)/s\ge\frac12\min\{d,s-d\}\ge N/(2\omega)$, $\Lambda\ge1/(2\omega)$ and $\rho/s\le\omega N^{-1/4}\le\frac18$ for $N$ large. We fix
\[
 m=N^{1/40},\qquad\varkappa=\tfrac52+\sqrt N(\rho/s)^2\le3+\omega^2,\qquad\delta=\varkappa m(\Lambda s)^{-1/2} .
\]

\begin{theorem}\label{thm:box}
Under these assumptions,
\[
 Z_d(H)=\frac{2\,\e^{sNh(\lambda)/2}}{(2\pi\Lambda)^{N/2}(\det Q)^{1/2}}\bigl(\e^{\Xi}+\mathcal E\bigr),\qquad\abs{\mathcal E}\le\tfrac12N^{-1/5},\qquad\abs\Xi\le1.7\,\omega .
\]
\end{theorem}

\begin{remark}\label{rem:box-ISMZ}
Let $\xi$ be a centred Gaussian vector of covariance $(2Q)^{-1}$, and put $\mathsf u(x)=c_4\sum_{uv\in E}(x_u+x_v)^4$ and $\mathsf v(x)=c_3\sum_{uv\in E}(x_u+x_v)^3$. By Lemma~\ref{lem:box-wick} below, applied to $\theta=(2/\Lambda)^{1/2}\xi$, we get $\Xi=4\E\mathsf u(\xi)/\Lambda^2-4\E\mathsf v(\xi)^2/\Lambda^3$. In our notation, \cite[Theorem~3.1]{ISMZ}, read in the arXiv version 2309.00190v2, states that $Z_d(H)$ equals\[\frac{2\,\e^{sNh(\lambda)/2}}{(2\pi\Lambda)^{N/2}(\det Q)^{1/2}}\exp\Bigl(\frac{4\E\mathsf u(\xi)}{\Lambda^2}-\frac{4\E\mathsf v(\xi)^2}{\Lambda^3}+O(N^{-1/2+\eps})\Bigr)\] under its hypotheses; we used $(\lambda^\lambda(1-\lambda)^{1-\lambda})^{-sN/2}=\e^{sNh(\lambda)/2}$, and their coefficient $\frac1{24}\lambda(1-\lambda)(1-6\lambda+6\lambda^2)$ is our $c_4$. So the main term of Theorem~\ref{thm:box} is theirs.

That theorem is deduced in \cite{ISMZ} from Theorem~11 of the published version of \cite{GIM} (Theorem~7.1 of the arXiv version 1906.02886v5). A published correction \cite{GIMcorr} replaces $(2\pi)$ by $(4\pi)$ in the prefactor of that theorem; the arXiv versions of \cite{GIM} predate the correction. The prefactor of \cite{ISMZ} is consistent with the corrected form.

As a check of the normalisation, for $H=K_N$ we have $\rho=1$, and Theorem~\ref{thm:C} gives $Z_d(K_N)=(1+o(1))B(D,d)$ for $\min\{d,D-d\}\ge N/\omega$, in agreement with Proposition~\ref{prop:regular}.
\end{remark}

\subsection{Linear algebra and Gaussian coordinates}

\begin{lemma}\label{lem:box-linalg}
\begin{enumerate}
\item The spectrum of $Q$ is $\{2s\}\cup\{s+\mu_i\}\subset[s-\rho,2s]$. Moreover $L\succeq0$ and $L\ind=0$. The matrix $P$ is the orthogonal projector onto the column space of $\mathsf B$, of rank $N$. We have $\sum_ep_e=\sum_{e,f}P_{ef}^2=N$, $\abs{P_{ef}}\le\sqrt{p_ep_f}$, $p_e\le2/(s-\rho)\le2.3/s$, and $S_1,S_2,S_3\le2.3N/s$.
\item Let $T=(I+A/s)^{-1/2}$. Then $T$ is symmetric, $T^2=sQ^{-1}$, $TQT=sI$, $\norm T\le1.07$ and $\norm{T^{-1}}\le\sqrt2$.
\item One can write $T=I+(2^{-1/2}-1)\Pi+T_1$, where $T_1\ind=0$ and $\norm{T_1}\le0.62\rho/s$. Moreover $\max_a\sum_b\abs{T_{ab}}\le\varkappa$.
\item Let $g$ be a standard Gaussian vector in $\R^N$, and put $\ell_e=(\Lambda s)^{-1/2}Tb_e$. For every bounded measurable $\vartheta:\R^N\to\C$,
\[
 \int_{\R^N}\e^{-\frac\Lambda2\theta^\T Q\theta}\vartheta(\theta)\,\dif\theta=G_Q\,\E\,\vartheta\bigl((\Lambda s)^{-1/2}Tg\bigr).
\]
The variables $Y_e=\theta_u+\theta_v=\ell_e\cdot g$ (for $e=uv$) satisfy:
\begin{itemize}
\item $\langle\ell_e,\ell_f\rangle=P_{ef}/\Lambda$, so that $\sigma_e^2:=\abs{\ell_e}^2\le2.3/(\Lambda s)$ and $\sum_e\sigma_e^2=N/\Lambda$;
\item $\abs{\ell_{ea}}\le2.14(\Lambda s)^{-1/2}$;
\item $\sum_e\abs{\ell_{ea}}\le\varkappa s(\Lambda s)^{-1/2}$ for every $a$.
\end{itemize}
\end{enumerate}
\end{lemma}

\begin{proof}
(1) The spectrum follows from $A\ind=s\ind$ and $\abs{\mu_i}\le\rho$. Moreover $\tr P=\tr(Q^{-1}Q)=N$, and $P^2=P$ since\[P^2=\mathsf BQ^{-1}(\mathsf B^\T\mathsf B)Q^{-1}\mathsf B^\T=\mathsf BQ^{-1}\mathsf B^\T.\] Then $p_e=b_e^\T Q^{-1}b_e\le\abs{b_e}^2/(s-\rho)$, and $2/(s-\rho)\le16/(7s)$ since $\rho\le s/8$. Hence:
\begin{itemize}
\item $S_1\le\max_ep_e\sum_ep_e$;
\item $S_2=p^\T Pp\le\abs p^2=S_1$;
\item $S_3\le\max_{e,f}\abs{P_{ef}}\sum_{e,f}P_{ef}^2$.
\end{itemize}

(2)--(3) Put $\mathsf r(x)=(1+x)^{-1/2}$. Since $A/s=\Pi+R/s$ with $\Pi R=R\Pi=0$, we have $T=\mathsf r(1)\Pi+\mathsf r(R/s)(I-\Pi)=I+(\mathsf r(1)-1)\Pi+T_1$, with $T_1=\mathsf r(R/s)-I$.
\begin{itemize}
\item The spectrum of $R/s$ lies in $[-\frac18,\frac18]$. Hence $\norm{T_1}\le\frac12(7/8)^{-3/2}\rho/s$.
\item Moreover $T_1=-R/(2s)+E_2$ with $\norm{E_2}\le0.53(\rho/s)^2$.
\item For the row sums: $(1-2^{-1/2})\Pi$ contributes at most $0.3$, and $R/(2s)$ at most $1$, since $\sum_b\abs{A_{ab}-s/N}=2s(1-s/N)$. Also $E_2$ contributes at most $0.53\sqrt N(\rho/s)^2$, since $\max_a\sum_b\abs{X_{ab}}\le\sqrt N\norm X$ for every matrix $X$. With the identity, the total is at most $\varkappa$.
\end{itemize}
Points~(2) are read on the eigenvalues.

(4) Substitute $\theta=(\Lambda s)^{-1/2}Tg$. Then $\frac\Lambda2\theta^\T Q\theta=\frac12\abs g^2$, and $(\Lambda s)^{-N}(\det T)^2=\Lambda^{-N}(\det Q)^{-1}$. The Gram relation follows from $T^2=sQ^{-1}$. Next, $\abs{\ell_{ea}}=(\Lambda s)^{-1/2}\abs{T_{ua}+T_{va}}\le2\norm T(\Lambda s)^{-1/2}$. The last bound follows from $\sum_{e=uv}(\abs{T_{ua}}+\abs{T_{va}})=s\sum_u\abs{T_{ua}}$.
\end{proof}

\begin{lemma}\label{lem:box-wick}
Let $\theta$ be a centred Gaussian vector of covariance $(\Lambda Q)^{-1}$, for instance $\theta=(\Lambda s)^{-1/2}Tg$. Put $Y_e=\theta_u+\theta_v$ for $e=uv$, $f_4=c_4\sum_eY_e^4$ and $\Psi_3=-c_3\sum_eY_e^3$. Then
\[
 \E f_4=\frac{1-6\Lambda}{8\Lambda}S_1,\qquad\E\Psi_3^2=\frac{c_3^2}{\Lambda^3}(9S_2+6S_3),\qquad\Xi=\E f_4-\tfrac12\E\Psi_3^2 .
\]
\end{lemma}

\begin{proof}
The vector $(Y_e)$ is centred Gaussian with covariance $P/\Lambda$. For centred jointly Gaussian variables with variances $a,a'$ and covariance $c'$, we have $\E Y^4=3a^2$ and $\E Y^3Y'^3=9aa'c'+6c'^3$. Finally $c_3^2=\Lambda^2(1-4\Lambda)/36$, since $(1-2\lambda)^2=1-4\Lambda$.
\end{proof}

\subsection{Fourier representation and localisation}

Expanding $\prod_{uv\in E}\bigl((1-\lambda)+\lambda\e^{i(\theta_u+\theta_v)}\bigr)$ and extracting the coefficient of $\prod_v\e^{id\theta_v}$ gives, with $\lambda^{\lambda\abs E}(1-\lambda)^{(1-\lambda)\abs E}=\e^{-sNh(\lambda)/2}$,
\begin{equation}\label{eq:box-fourier}
 Z_d(H)=\e^{sNh(\lambda)/2}(2\pi)^{-N}\mathcal J,\qquad\mathcal J=\int_{\mathcal C}F(\theta)\,\dif\theta,\qquad F(\theta)=\prod_{uv\in E}\phi(\theta_u+\theta_v),
\end{equation}
where $\mathcal C=(-\pi,\pi]^N$.

The integrand has two symmetries.
\begin{itemize}
\item Since $\phi(t+2\pi)=\e^{-2\pi i\lambda}\phi(t)$ and $\lambda s=d$ is an integer, $F$ is $2\pi$-periodic in each variable.
\item Since $\lambda\abs E=Nd/2$ is an integer, $F(\theta+\pi\ind)=F(\theta)$.
\end{itemize}

Put $w_v=\e^{i\theta_v}$, $\bar w=\frac1N\sum_vw_v$ and $\mathcal D=\sum_v\abs{w_v-\bar w}^2$. We use three elementary facts.
\begin{itemize}
\item $\abs{\phi(t)}^2=1-2\Lambda(1-\cos t)$. Hence $\abs{\phi(t)}\le\e^{-\Lambda(1-\cos t)}$. Since $\Lambda\le\frac14$, also $\abs{\phi(t)}\ge\abs{\cos(t/2)}$.
\item $2(1-\cos(\theta_u+\theta_v))=\abs{w_uw_v-1}^2=\abs{w_v-\overline{w_u}}^2$.
\item Writing $x=\cos\theta$, $y=\sin\theta$ (coordinatewise) and decomposing $x$ and $y$ along $\ind$ and $\ind^\perp$, we get
\begin{equation}\label{eq:box-meanfield}
 \sum_{uv\in E}\bigl(1-\cos(\theta_u+\theta_v)\bigr)=\tfrac12x^\T Lx+\tfrac12y^\T Qy\ \ge\ \tfrac12(s-\rho)\mathcal D+sN(\operatorname{Im}\bar w)^2 .
\end{equation}
\end{itemize}

\begin{lemma}[localisation]\label{lem:box-loc0}
Let $0<\eps\le\frac14$ and $a=N^{-1/2+\eps}$. Put $B_0=[-a,a]^N$ and $B_\pi=\{\theta\in\mathcal C:\abs{\theta_v}\ge\pi-a\text{ for all }v\}$. For $N$ large, depending on $\omega$ and $\eps$,
\[
 \int_{\mathcal C\setminus(B_0\cup B_\pi)}\abs F\le\e^{-N^\eps}G_Q,\qquad\text{hence}\qquad\Bigl|\mathcal J-2\int_{B_0}F\Bigr|\le\e^{-N^\eps}G_Q .
\]
\end{lemma}

\begin{proof}
The second claim follows from the first, since $\int_{B_\pi}F=\int_{B_0}F$ by the two symmetries. Put $f=\abs F$, $k_0=N^{\eps/8}$ and, for $k>0$,
\[
 R_\pm(k)=\Bigl\{\theta\in\mathcal C:\sum_v\abs{w_v\mp1}^2\le k\Bigr\},\qquad\mathcal J_+(k)=\int_{R_+(k)}f .
\]
Note that $(2\pi)^N\le\e^{N\log N}G_Q$, because $\det Q\le(2s)^N$ and $\Lambda s\le N/4$.

\emph{Step 1: far from both points.} We have $\sum_v\abs{w_v\mp1}^2=\mathcal D+N\abs{\bar w\mp1}^2$. If $\mathcal D\le k_0/8$ and $N(\operatorname{Im}\bar w)^2\le k_0/8$, then $\abs{\bar w}^2=1-\mathcal D/N$, so the real part $\alpha$ of $\bar w$ satisfies $1-\abs\alpha\le k_0/(4N)$. Hence $\theta\in R_+(k_0)\cup R_-(k_0)$. Otherwise \eqref{eq:box-meanfield} gives $f\le\e^{-\Lambda(s-\rho)k_0/16}$. So
\[
 \int_{\mathcal C\setminus(R_+(k_0)\cup R_-(k_0))}f\le\e^{N\log N-N^{1+\eps/8}/(64\omega)}G_Q .
\]

\emph{Step 2: one vertex.} Let $\eps/4\le\eta\le\eps$, $\beta=N^{-1/2+\eta}$ and $k_0\le k\le4k_0$. Fix a vertex $v$ and the angles $\theta_u$, $u\ne v$, with $\sum_{u\ne v}\abs{w_u-1}^2\le k$. We show that, for $N$ large,
\begin{equation}\label{eq:box-onevertex}
 \int_{\abs{w_v-1}\ge\beta/2}f\,\dif\theta_v\le\chi(\beta)\int_{\abs{w_v-1}<\beta/2}f\,\dif\theta_v,\qquad\chi(\beta)=\e^{-N^{2\eta}/(256\omega)} .
\end{equation}
Only the $s$ factors of $f$ at $v$ depend on $\theta_v$. Call a neighbour $u$ of $v$ \emph{good} if $\abs{w_u-1}<\frac12$. There are at most $4k\le16k_0\le s/2$ bad neighbours, so the number $n$ of good ones is at least $s/2$. Let $z$ be the mean of the $\overline{w_u}$ over the good neighbours. By the Cauchy--Schwarz inequality,
\[
 \abs{z-1}\le\sqrt{k/n}\le\sqrt{8k_0/s}\le2\sqrt\omega\,N^{\eps/16-1/2}\le\beta/4 .
\]

\emph{The tail.} If $\abs{w_v-1}\ge\beta/2$, then $\abs{w_v-z}\ge\beta/4$. The first two facts give
\[
 \prod_{u\text{ good}}\abs{\phi(\theta_u+\theta_v)}\le\exp\Bigl(-\frac\Lambda2\sum_{u\text{ good}}\abs{w_v-\overline{w_u}}^2\Bigr)\le\e^{-\Lambda n\beta^2/32}\le\e^{-\Lambda s\beta^2/64}.
\]
The other factors are at most $1$. So the left-hand side of \eqref{eq:box-onevertex} is at most $2\pi\e^{-\Lambda s\beta^2/64}$, times the factors that do not depend on $\theta_v$.

\emph{The centre.} Let $\bar\theta$ be the mean of the $\theta_u$ over the good neighbours, with $\theta_u\in(-\pi,\pi]$. Let $I=[-\bar\theta-N^{-1},-\bar\theta+N^{-1}]$.
\begin{itemize}
\item Since $\abs{w-1}\ge2\abs\theta/\pi$ for $\abs\theta\le\pi$, we have $\abs{\theta_u}<\pi/4$ for good $u$ and $\abs{\bar\theta}\le\frac\pi2\sqrt{k/n}\le\pi\beta/8$. So $I$ lies in $\{\abs{w_v-1}<\beta/2\}$.
\item For $\theta_v\in I$ we have $\abs{\theta_u+\theta_v}\le2$ for good $u$, and
\[
 \sum_{u\text{ good}}(\theta_u+\theta_v)^2\le2\sum_{u\text{ good}}\theta_u^2+2s/N^2\le\tfrac{\pi^2}2k+1 .
\]
Since $-\log\cos x\le0.62x^2$ for $\abs x\le1$, the good factors have product at least $\e^{-k-1}$ on $I$.
\item Each bad factor is at least $\abs{\cos((\theta_u+\theta_v)/2)}\ge\upsilon$, except on a set of $\theta_v\in I$ of measure at most $2\pi\upsilon$. With $\upsilon=1/(8\pi kN)$, this leaves a subset of $I$ of measure at least $N^{-1}$ where all the factors at $v$ have product at least $\e^{-k-1}\upsilon^{4k}\ge\e^{-20k_0\log N}$, for $N$ large.
\end{itemize}
So the right-hand integral in \eqref{eq:box-onevertex} is at least $\e^{-21k_0\log N}$, times the same factors.

Finally $\Lambda s\beta^2\ge N^{2\eta}/(2\omega)$ and $k_0\log N=o(N^{2\eta}/\omega)$; this gives \eqref{eq:box-onevertex}.

\emph{Step 3: iteration.} Integrating \eqref{eq:box-onevertex} over the other angles gives, for $k_0\le k\le4k_0$,
\[
 \int_{R_+(k)\cap\{\abs{w_v-1}\ge\beta/2\}}f\le\chi(\beta)\,\mathcal J_+(k+\beta^2/4).
\]
Take $\beta_0=N^{-1/2+\eps/4}$, $q=N\chi(\beta_0)$ and $B_{\beta_0}=\{\abs{w_v-1}<\beta_0/2\text{ for all }v\}$. A point of $R_+(k)$ is in $B_{\beta_0}$, or has some $\abs{w_v-1}\ge\beta_0/2$. Hence
\[
 \mathcal J_+(k)\le\int_{B_{\beta_0}}f+q\,\mathcal J_+(k+\beta_0^2/4).
\]
Iterating $n_1=\lfloor N^{1-3\eps/8}\rfloor$ times from $k=2k_0$, the threshold stays below $2k_0+n_1\beta_0^2/4\le3k_0$. As $q\le\frac12$,
\[
 \mathcal J_+(2k_0)\le2\int_{B_{\beta_0}}f+q^{n_1}(2\pi)^N .
\]
On $B_{\beta_0}$ every $\abs{\theta_v}<\beta_0$, and $1-\cos t\ge t^2/2-t^4/24$ gives
\[
 f\le\exp\Bigl(-\frac\Lambda2\theta^\T Q\theta+\frac\Lambda{24}\sum_{uv\in E}(\theta_u+\theta_v)^4\Bigr)\le\e^{N^\eps/12}\e^{-\frac\Lambda2\theta^\T Q\theta},
\]
because $\sum_E(\theta_u+\theta_v)^4\le\frac{sN}2(2\beta_0)^4\le8N^\eps$. So $\int_{B_{\beta_0}}f\le\e^{N^\eps/12}G_Q$. Also $q^{n_1}\le\e^{-N^{1+\eps/8}/(1024\omega)}$.

\emph{Step 4: conclusion.} If $\theta\in R_+(k_0)\setminus B_0$, some $\abs{\theta_v}>a$, and then $\abs{w_v-1}\ge2a/\pi\ge a/2$. Step~3 with $\beta=a$ gives
\[
 \int_{R_+(k_0)\setminus B_0}f\le N\chi(a)\,\mathcal J_+(2k_0)\le N\e^{-N^{2\eps}/(256\omega)}\bigl(2\e^{N^\eps/12}+1\bigr)G_Q .
\]
The map $\theta\mapsto\theta+\pi\ind$ (modulo $2\pi$) preserves $f$ and sends $R_-(k_0)\setminus B_\pi$ onto $R_+(k_0)\setminus B_0$. Adding Step~1, and using $\omega=o(\log N)$, gives the claim for $N$ large.
\end{proof}

We apply Lemma~\ref{lem:box-loc0} with $\eps=\frac1{100}$, and then pass to a box adapted to the Gaussian coordinates.

\begin{lemma}\label{lem:box-loc}
Let $B'=\{\theta:\abs{((\Lambda s)^{1/2}T^{-1}\theta)_a}\le m\text{ for all }a\}$. Then $B'\subseteq[-\delta,\delta]^N$, and for $N$ large
\[
 \Bigl|\mathcal J-2\int_{B'}F\Bigr|\le4\e^{-N^{1/100}}G_Q .
\]
\end{lemma}

\begin{proof}
The inclusion follows from Lemma~\ref{lem:box-linalg}(3), and $\delta\le N^{-1/2+1/40+o(1)}<\frac\pi2$. Let $a=N^{-1/2+1/100}$ and $B_0=[-a,a]^N$.
\begin{itemize}
\item The set $B'\setminus B_0$ lies in $\mathcal C\setminus(B_0\cup B_\pi)$. By Lemma~\ref{lem:box-loc0}, the integral of $\abs F$ over it is at most $\e^{-N^{1/100}}G_Q$.
\item On $B_0$, as in Step~3 above, $\abs F\le\e^{N^{1/25}/12}\e^{-\frac\Lambda2\theta^\T Q\theta}$. By Lemma~\ref{lem:box-linalg}(4), the integral of $\abs F$ over $B_0\setminus B'$ is at most $\e^{N^{1/25}/12}G_Q\,\PP(g\notin[-m,m]^N)\le2N\e^{N^{1/25}/12-N^{1/20}/2}G_Q$.
\end{itemize}
Conclude with Lemma~\ref{lem:box-loc0}.
\end{proof}

\subsection{The integrand on the box}

Let $v(t)=\log\phi(t)+\frac\Lambda2t^2+ic_3t^3$, with the principal logarithm.

\begin{lemma}\label{lem:box-taylor}
For real $\abs t\le\frac12$:
\[
 \abs{v(t)}\le5.2\Lambda t^4,\qquad\abs{v(t)-c_4t^4}\le5.2\Lambda\abs t^5,\qquad\abs{v'(t)}\le26\Lambda\abs t^3 .
\]
\end{lemma}

\begin{proof}
Let $X$ be the centred variable equal to $1-\lambda$ with probability $\lambda$ and to $-\lambda$ otherwise. Then $\abs X\le1$, $\E X^2=\Lambda$ and $\phi(z)=\E\e^{izX}$. So $\abs{\phi(z)-1}\le\frac\e2\Lambda\le0.34$ for $\abs z\le1$. Hence $w=\log\phi+\frac\Lambda2z^2$ is holomorphic on a neighbourhood of the closed unit disc, with $\abs w\le2.56\Lambda$ there.

Its Taylor series starts with $-ic_3z^3+c_4z^4$, given by the third and fourth cumulants of $X$. By the Cauchy estimates, its coefficients are at most $2.56\Lambda$ in modulus. Sum the series for $\abs t\le\frac12$.
\end{proof}

On $B'$ we have $\abs{Y_e}\le2\delta\le\frac12$. By Lemma~\ref{lem:box-linalg}(4), with $\mathsf C=[-m,m]^N$,
\begin{equation}\label{eq:box-rep}
 \int_{B'}F=G_Q\,\E\bigl[\ind_{\mathsf C}(g)\,\e^{i\Psi_3+V}\bigr],\qquad\Psi_3=-c_3\sum_eY_e^3,\quad V=\sum_ev(Y_e),
\end{equation}
where $Y_e=\ell_e\cdot g$. Moreover $\Psi_3=\sum_{a,b,c}\mathsf F_{abc}g_ag_bg_c$, with the symmetric tensor $\mathsf F_{abc}=-c_3\sum_e\ell_{ea}\ell_{eb}\ell_{ec}$. Also $\E\Psi_3=0$.

\subsection{The cubic phase}

\begin{lemma}\label{lem:box-hoeffding}
Put $\alpha_a=\mathsf F_{aaa}$, $\beta_a=3\sum_{b\ne a}\mathsf F_{abb}$ and $\varphi_a(t)=\alpha_at^3+\beta_at$. Then $\varphi_a(g_a)=\E[\Psi_3\mid g_a]$, and $\mathrm{Rest}=\Psi_3-\sum_a\varphi_a(g_a)$ is orthogonal to every function of a single coordinate. For $N$ large,
\[
 \E\,\mathrm{Rest}^2=6\sum_{(a,b,c)\text{ not all equal}}\mathsf F_{abc}^2\le\frac N{6\Lambda s^2}\Bigl(4.5+\frac{24\rho}{\sqrt s}\Bigr)^2\le200\,\omega^3N^{-1/2}.
\]
\end{lemma}

\begin{proof}
Write $g_ag_b^2=g_a(g_b^2-1)+g_a$. Then
\[
 \mathrm{Rest}=3\sum_{a\ne b}\mathsf F_{abb}\,g_a(g_b^2-1)+\sum_{a,b,c\text{ distinct}}\mathsf F_{abc}\,g_ag_bg_c .
\]
These terms are orthogonal to each other and to the functions of one coordinate. Their squared norms are $2$ and $1$, which gives the identity.

For the bound, write $\ell_e=q_e+\zeta\ind+k_e$, using Lemma~\ref{lem:box-linalg}(3). Here:
\begin{itemize}
\item $q_e=(\Lambda s)^{-1/2}b_e$;
\item $\zeta=2(2^{-1/2}-1)(\Lambda s)^{-1/2}/N$;
\item $k_e=(\Lambda s)^{-1/2}T_1b_e$.
\end{itemize}
Expand $\sum_e\ell_e^{\otimes3}$ into $27$ terms, and put $\nu=\sqrt N\Lambda^{-3/2}s^{-1}$. We bound the norm of the off-diagonal part of each term.
\begin{itemize}
\item The term $\sum_eq_e^{\otimes3}$ has off-diagonal entries $(\Lambda s)^{-3/2}$ at $3Ns$ triples; its contribution is $\sqrt3\,\nu$.
\item Each of the $19$ terms containing some $k_e$ has norm at most $1.25(\rho/\sqrt s)\nu$. Indeed, $\norm{\sum_ek_e\otimes w_e}\le\norm{(k_e)_e}_{\mathrm{op}}\,(\sum_e\abs{w_e}^2)^{1/2}$, and $\norm{(k_e)_e}_{\mathrm{op}}^2=(\Lambda s)^{-1}\norm{T_1QT_1}\le0.77\rho^2/(\Lambda s^2)$.
\item The $7$ terms with $\zeta\ind$ and no $k_e$ contribute at most $2.6\,\nu$, since $\sum_eq_e\otimes q_e=Q/(\Lambda s)$ and $\norm Q_F^2\le2Ns^2$.
\end{itemize}
Finally $c_3^2\le\Lambda^2/36$, $\rho/\sqrt s\le\sqrt{2\omega}N^{1/4}$ and $N/(\Lambda s^2)\le\omega^2/N$.
\end{proof}

\begin{lemma}\label{lem:box-phase}
For $N$ large, $\bigl|\E\e^{i\Psi_3}-\e^{-\E\Psi_3^2/2}\bigr|\le\eps_{\mathrm{ph}}:=14.3\,\omega^{3/2}N^{-1/4}$.
\end{lemma}

\begin{proof}
By Lemma~\ref{lem:box-linalg}(4), $\abs{\alpha_a}\le\frac{2.14^2}6\varkappa(\Lambda s)^{-1/2}$ and $\abs{\beta_a}\le1.15\varkappa(\Lambda s)^{-1/2}$. So both are at most $\tau:=1.2\varkappa(\Lambda s)^{-1/2}$.

Let $\varphi=\alpha g^3+\beta g$ with $g$ standard Gaussian, $\abs\alpha,\abs\beta\le\tau$ and $v_\varphi=\E\varphi^2\le22\tau^2$. Since $\varphi$ is odd, Taylor's formula gives
\[
 \abs{\E\e^{i\varphi}-\e^{-v_\varphi/2}}\le\frac{\E\varphi^4}{24}+\frac{v_\varphi^2}8\le680\tau^4,
\]
because $\E(\abs g^3+\abs g)^4=14868$.

Next, $\abs{\E\e^{i\Psi_3}-\E\e^{i\sum_a\varphi_a(g_a)}}\le\E\abs{\mathrm{Rest}}$. By independence, $\E\e^{i\sum_a\varphi_a(g_a)}=\prod_a\E\e^{i\varphi_a(g_a)}$, and $\abs{\prod z_a-\prod w_a}\le\sum\abs{z_a-w_a}$ for complex numbers of modulus at most $1$. By orthogonality, $\sum_a\E\varphi_a(g_a)^2=\E\Psi_3^2-\E\,\mathrm{Rest}^2$.

Altogether the error is at most $(\E\,\mathrm{Rest}^2)^{1/2}+\frac12\E\,\mathrm{Rest}^2+680N\tau^4$. Here $680N\tau^4\le5641\varkappa^4\omega^2/N$. Conclude by Lemma~\ref{lem:box-hoeffding}.
\end{proof}

\subsection{The real part}

\begin{lemma}[bounded differences]\label{lem:box-mcd}
Let $\mu=\bigotimes_{a\le N}\mu_a$ be a product of probability measures, and let $G$ be a bounded measurable real function. Suppose that $\abs{G(x)-G(x')}\le c_a$ whenever $x$ and $x'$ differ only in the coordinate $a$. Put $\bar G=\int G\,\dif\mu$. Then, for every real $t$,
\[
 \int\e^{t(G-\bar G)}\dif\mu\le\exp\Bigl(\frac{t^2}8\sum_ac_a^2\Bigr),\qquad\int(G-\bar G)^2\dif\mu\le\frac\e4\sum_ac_a^2 .
\]
\end{lemma}

This is McDiarmid's form of the bounded-differences inequality; we include the proof.

\begin{proof}
Integrate first in $x_1$. For fixed $x'=(x_2,\dots,x_N)$, the function $x_1\mapsto G(x_1,x')-\int G(\cdot,x')\dif\mu_1$ is centred and takes values in an interval of length $c_1$. By Hoeffding's lemma (Section~\ref{ss:classical}), its exponential moment is at most $\e^{t^2c_1^2/8}$. The function $x'\mapsto\int G(\cdot,x')\dif\mu_1$ has bounded differences $c_2,\dots,c_N$, so the first claim follows by induction on $N$. For the second, use $x^2\le(\e^{tx}+\e^{-tx})/t^2$ with $t^2=8/\sum_ac_a^2$.
\end{proof}

\begin{lemma}\label{lem:box-D}
If $x,x'\in\mathsf C$ differ only in the coordinate $a$, then $\abs{V(x)-V(x')}\le c_a:=416\varkappa^4m^4/(\Lambda s)$. Hence
\[
 \mathcal S:=\sum_ac_a^2\le7\cdot10^5\,\varkappa^8\omega^2N^{-4/5}.
\]
\end{lemma}

\begin{proof}
On the segment $[x,x']$, $\abs{Y_e}\le2\delta\le\frac12$ and $\partial_aV=\sum_ev'(Y_e)\ell_{ea}$. Lemmas~\ref{lem:box-taylor} and~\ref{lem:box-linalg}(4) give
\[
 \abs{\partial_aV}\le26\Lambda(2\delta)^3\varkappa s(\Lambda s)^{-1/2}=208\varkappa^4m^3/(\Lambda s).
\]
Multiply by $\abs{x_a-x'_a}\le2m$. Finally $(\Lambda s)^{-2}\le4\omega^2/N^2$ and $m^8=N^{1/5}$.
\end{proof}

\subsection{Proof of Theorem~\ref{thm:box}}
Put $p_c=\PP(g\notin\mathsf C)\le2N\e^{-m^2/2}$. Let $\mu$ be the law of $g$ conditioned on $\mathsf C$; it is a product of truncated Gaussian laws. Put $D_V=V-\E_\mu V$. Then
\[
 \E\bigl[\ind_{\mathsf C}(g)\e^{i\Psi_3+V}\bigr]=(1-p_c)\,\e^{\E_\mu V}\,\E_\mu\bigl[\e^{i\Psi_3}\e^{D_V}\bigr].
\]

\emph{The real part.} Lemmas~\ref{lem:box-mcd} and~\ref{lem:box-D}, applied to $\operatorname{Re}V$ and to $\operatorname{Im}V$, give $\E_\mu\abs{D_V}^2\le\frac\e2\mathcal S$ and $\E_\mu\e^{2\operatorname{Re}D_V}\le\e^{\mathcal S/2}$. Since $\abs{\e^{D_V}-1}\le\abs{D_V}(1+\e^{\operatorname{Re}D_V})$ and $\abs{\e^{i\Psi_3}}=1$, the Cauchy--Schwarz inequality gives
\[
 \bigl|\E_\mu[\e^{i\Psi_3}(\e^{D_V}-1)]\bigr|\le\sqrt{\e\mathcal S/2}\,(1+\e^{\mathcal S/4})\le2.7\sqrt{\mathcal S}.
\]

\emph{The phase.} $\abs{\E_\mu\e^{i\Psi_3}-\E\e^{i\Psi_3}}\le2p_c/(1-p_c)\le4p_c$; then apply Lemma~\ref{lem:box-phase}.

\emph{The mean of $V$.}
\begin{itemize}
\item On $\mathsf C$, Lemma~\ref{lem:box-taylor} gives
\[
 \abs{V-f_4}\le5.2\Lambda\sum_e\abs{Y_e}^5\le5.2\Lambda\frac{sN}2(2\delta)^5\le\eta_1:=84\varkappa^5m^5(2\omega)^{3/2}N^{-1/2}.
\]
\item By Lemma~\ref{lem:box-wick} and Lemma~\ref{lem:box-linalg}(1), $\abs{\E f_4}\le S_1/(8\Lambda)\le0.58\,\omega$.
\item By Minkowski's inequality, $(\E f_4^2)^{1/2}\le\abs{c_4}\sum_e(\E Y_e^8)^{1/2}=\sqrt{105}\,\abs{c_4}S_1/\Lambda^2\le2\,\omega$.
\end{itemize}
Hence, using $\E[f_4\ind_{\mathsf C}]=\E f_4-\E[f_4\ind_{\mathsf C^c}]$ and the Cauchy--Schwarz inequality,
\[
 \abs{\E_\mu V-\E f_4}\le\eps_V:=\eta_1+2\bigl(2\omega\,p_c^{1/2}+0.58\,\omega\,p_c\bigr).
\]

\emph{Assembly.} By Lemmas~\ref{lem:box-wick} and~\ref{lem:box-linalg}(1), $\E\Psi_3^2\le\frac{15\cdot2.3}{36}\frac N{\Lambda s}\le1.92\,\omega$, since $c_3^2\le\Lambda^2/36$. Hence
\[
 \abs\Xi\le\abs{\E f_4}+\tfrac12\E\Psi_3^2\le1.7\,\omega .
\]
Since $\e^\Xi=\e^{\E f_4}\e^{-\E\Psi_3^2/2}$ and $\abs{\e^x-1}\le2\abs x$ for $\abs x\le1$, the three estimates above give
\[
 \Bigl|\E\bigl[\ind_{\mathsf C}(g)\e^{i\Psi_3+V}\bigr]-\e^\Xi\Bigr|\le\e^{0.58\omega}\bigl(2\eps_{\mathrm{ph}}+5.4\sqrt{\mathcal S}+2\eps_V+10p_c\bigr)\le\tfrac14N^{-1/5}
\]
for $N$ large. Indeed:
\begin{itemize}
\item $\e^{\omega}=N^{o(1)}$ and $\varkappa\le3+\omega^2$;
\item $\eps_{\mathrm{ph}}=N^{-1/4+o(1)}$, $\sqrt{\mathcal S}=N^{-2/5+o(1)}$ and $\eta_1=N^{-3/8+o(1)}$;
\item $p_c\le\e^{-N^{1/20}/3}$.
\end{itemize}

By \eqref{eq:box-rep} and Lemma~\ref{lem:box-loc}, $\mathcal J=2G_Q(\e^\Xi+\mathcal E)$ with $\abs{\mathcal E}\le\frac14N^{-1/5}+2\e^{-N^{1/100}}\le\frac12N^{-1/5}$. The theorem follows from~\eqref{eq:box-fourier} and $(2\pi)^{-N}G_Q=(2\pi\Lambda)^{-N/2}(\det Q)^{-1/2}$.
\qed

\subsection{Comparison with \texorpdfstring{$B(s,d)$}{B(s,d)}}

\emph{Purpose and idea.} Lemma~\ref{lem:box-compare} shows that the main term of Theorem~\ref{thm:box} is $B(s,d)$, up to errors bounded in terms of $\rho$. When $\rho$ is small compared with $s$, the eigenvalues of $Q$ on $\ind^\perp$ are close to $s$. So the entries of $P$ are close to $b_e^\T b_f/s$; three exact identities and one bound, (F1)--(F4) below, make this precise. Then:
\begin{itemize}
\item the sums $S_1$, $S_2$, $S_3$ are close to $2N/s$, $2N/s$ and $N/s$;
\item the determinant is computed from the spectrum of $A$;
\item the remaining main terms coincide with those of Stirling's formula for $B(s,d)$.
\end{itemize}

\begin{lemma}\label{lem:box-compare}
Let $H$ be an $s$-regular graph on $[N]$ with $s\ge4$ and $\rho=\rho(H)\le s/2$, and let $1\le d\le s-1$. Put $m_*=\frac2N+\frac{4\rho}s$ and
\[
 M_d(H)=\frac{2\,\e^{sNh(\lambda)/2}}{(2\pi\Lambda)^{N/2}(\det Q)^{1/2}}\,\e^\Xi .
\]
Then
\[
 \abs{\log M_d(H)-\log B(s,d)}\le\frac{Nm_*^2}{8\Lambda s}+\frac{3N}{4\Lambda s^2}+\frac{Nm_*}{3\Lambda s}+\frac{\rho N}{3s^2}+\frac N{120\min\{d,s-d\}^3}.
\]
\end{lemma}

\begin{proof}
\emph{Step 1: four facts.} Put $K=sQ^{-1}-I$ and $\epsilon_{ef}=b_e^\T Kb_f$. Since $b_e^\T b_f=\abs{e\cap f}$, which is $2$ if $e=f$,
\[
 sP_{ef}=\abs{e\cap f}+\epsilon_{ef}.
\]
\begin{enumerate}
\item[(F1)] $\sum_eP_{ee}=\tr P=N$.
\item[(F2)] $P\ind_E=\ind_E$, because $\ind_E=\frac12\mathsf B\ind$ lies in the column space of $\mathsf B$.
\item[(F3)] $\sum_{e,f}\epsilon_{ef}^2=\tr(\mathsf BK\mathsf B^\T\mathsf BK\mathsf B^\T)=\tr(KQKQ)=\tr(A^2)=sN$, because $KQ=sI-Q=-A$.
\item[(F4)] $\abs{\epsilon_{ef}}\le m_*$ for all $e,f$. Indeed $Q/s=2\Pi+(I-\Pi)+R/s$, so
\[
 K=(Q/s)^{-1}-I=-\frac{\Pi}2+\sum_{j\ge1}\Bigl(-\frac Rs\Bigr)^j,
\]
and the series has norm at most $(\rho/s)/(1-\rho/s)\le2\rho/s$. Since $b_e^\T\Pi b_f=4/N$ and $\norm{b_e}=\sqrt2$, $\abs{\epsilon_{ef}}\le2/N+2\cdot2\rho/s$.
\end{enumerate}

\emph{Step 2: the sums $S_1$, $S_2$, $S_3$.} Put $\delta_e=\frac s2P_{ee}-1=\frac12\epsilon_{ee}$. By (F1), $\sum_e\delta_e=\frac s2N-\abs E=0$. By (F4), $\sum_e\delta_e^2\le\abs Em_*^2/4=sNm_*^2/8$. Hence
\[
 S_1=\frac4{s^2}\sum_e(1+\delta_e)^2=\frac{2N}s+\frac4{s^2}\sum_e\delta_e^2,\qquad 0\le S_1-\frac{2N}s\le\frac{Nm_*^2}{2s}.
\]
With $p=\frac2s(\ind_E+\delta)$, (F2) gives $S_2=p^\T Pp=\frac4{s^2}\bigl(\abs E+2\ind_E^\T\delta+\delta^\T P\delta\bigr)=\frac{2N}s+\frac4{s^2}\delta^\T P\delta$. Since $0\le\delta^\T P\delta\le\norm\delta^2$, we get $0\le S_2-\frac{2N}s\le\frac{Nm_*^2}{2s}$.

For $S_3$, expand $s^3S_3=\sum_{e,f}(\abs{e\cap f}+\epsilon_{ef})^3$. Two distinct edges share at most one vertex, and there are $Ns(s-1)$ ordered pairs of distinct edges sharing a vertex. Hence
\[
 \sum_{e,f}\abs{e\cap f}^3=Ns^2+3Ns,\qquad\sum_{e,f}\abs{e\cap f}^2\le Ns^2+Ns.
\]
By (F3) and (F4),
\[
 \sum_{e,f}\abs{e\cap f}^2\abs{\epsilon_{ef}}\le m_*(Ns^2+Ns),\qquad \sum_{e,f}\abs{e\cap f}\epsilon_{ef}^2\le2sN,\qquad \sum_{e,f}\abs{\epsilon_{ef}}^3\le m_*sN .
\]
Therefore $\abs{s^3S_3-Ns^2}\le3Ns+3m_*(Ns^2+Ns)+6sN+m_*sN$. As $s\ge4$,
\[
 \Bigl|S_3-\frac Ns\Bigr|\le\frac{9N}{s^2}+\frac{4Nm_*}s .
\]

\emph{Step 3: the exponent.} Replacing $S_1,S_2,S_3$ by $\frac{2N}s,\frac{2N}s,\frac Ns$ gives $\frac{(1-6\Lambda)N}{4\Lambda s}-\frac{(1-4\Lambda)N}{3\Lambda s}=-\frac{(1+2\Lambda)N}{12\Lambda s}$. As $0<\Lambda\le\frac14$, we have $\abs{1-6\Lambda}\le1$ and $0\le1-4\Lambda\le1$. So Step~2 gives
\[
 \Xi=-\frac{(1+2\Lambda)N}{12\Lambda s}+e_\Xi,\qquad \abs{e_\Xi}\le\frac{Nm_*^2}{8\Lambda s}+\frac{3N}{4\Lambda s^2}+\frac{Nm_*}{3\Lambda s}.
\]

\emph{Step 4: the determinant.} The eigenvalues of $Q/s$ are $2$ and $1+\mu_i/s$, $i\ge2$, with $\abs{\mu_i/s}\le\frac12$. Moreover $\sum_{i\ge2}\mu_i=\tr A-s=-s$ and $\sum_{i\ge2}\mu_i^2=\tr A^2-s^2=sN-s^2$. Using $\abs{\log(1+x)-x+\frac{x^2}2}\le\frac23\abs x^3$ for $\abs x\le\frac12$,
\[
 \log\det(Q/s)=\log2-\frac12-\frac N{2s}+E_4,\qquad \abs{E_4}\le\frac{2\rho}{3s^3}\sum_{i\ge2}\mu_i^2\le\frac{2\rho N}{3s^2}.
\]

\emph{Step 5: the normalisation.} By Stirling's formula with the bounds of Section~\ref{ss:classical}, and $\frac1d+\frac1{s-d}=\frac1{\Lambda s}$,
\[
 \log\binom sd=s\,h(\lambda)-\frac12\log(2\pi\Lambda s)+\frac1{12s}\Bigl(1-\frac1\Lambda\Bigr)+e_6,\qquad\abs{e_6}\le\frac1{120\min\{d,s-d\}^3}.
\]
By \eqref{eq:Bentropy} and $\log c=\frac12\log2+\frac14$,
\[
 \log B(s,d)=\frac12\log2+\frac14+\frac{sN}2h(\lambda)-\frac N2\log(2\pi\Lambda s)+\frac N{12s}\Bigl(1-\frac1\Lambda\Bigr)+Ne_6 .
\]

\emph{Step 6: assembly.} Since $\log\det Q=N\log s+\log\det(Q/s)$, Steps~3 and~4 give
\[
 \log M_d(H)=\frac12\log2+\frac14+\frac{sN}2h(\lambda)-\frac N2\log(2\pi\Lambda s)+\frac N{4s}-\frac{(1+2\Lambda)N}{12\Lambda s}+e_\Xi-\frac{E_4}2 .
\]
Moreover $\frac N{4s}-\frac{(1+2\Lambda)N}{12\Lambda s}=\frac N{12s}\bigl(1-\frac1\Lambda\bigr)$. So $\log M_d(H)-\log B(s,d)=e_\Xi-\frac12E_4-Ne_6$.
\end{proof}

\begin{remark}\label{rem:typical}
The term of order $N/(\Lambda s)$ in $\Xi$ and the term of order $N/s$ in $-\frac12\log\det Q$ add up exactly to the term $\frac N{12s}(1-\frac1\Lambda)$ of Stirling's formula. This is why $B(s,d)$, with the constant $c=\sqrt2\e^{1/4}$, is the right normalisation. The constant comes from the eigenvalue $2s$ of $Q$, through the factor $2^{-1/2}$ of $(\det Q)^{-1/2}$ against the factor $2$ of Theorem~\ref{thm:box}, and from the term $-\frac12$ of Step~4.
\end{remark}

\subsection{Proof of Theorem~\ref{thm:C}}
Under the standing assumptions, $m_*\le4.1\,\omega N^{-1/4}$, $N/(\Lambda s)\le2\omega$, $N/s\le\omega/2$ and $\min\{d,s-d\}\ge N/\omega$. So the bound of Lemma~\ref{lem:box-compare} is at most
\[
 4.21\,\omega^3N^{-1/2}+\frac{0.75\,\omega^2}N+2.74\,\omega^2N^{-1/4}+0.17\,\omega^2N^{-1/4}+\frac{\omega^3}{120N^2}\le3\,\omega^2N^{-1/4}
\]
for $N$ large. By Theorem~\ref{thm:box}, $Z_d(H)=M_d(H)(1+x)$ with $\abs x=\abs{\mathcal E}\e^{-\Xi}\le\frac12N^{-1/5}\e^{1.7\omega}\le\frac14N^{-1/6}$. As $\abs{\log(1+x)}\le1.2\abs x$ for $\abs x\le\frac14$,
\[
 \abs{\log X(H,d)}\le0.3\,N^{-1/6}+3\,\omega^2N^{-1/4}\le2N^{-1/6}=\eps_N .
\]
\qed

%% file: sections/05-random-hosts.tex
\section{Random hosts}\label{sec:random}

\emph{Notation and purpose.} Recall that $\mu_s$ is the uniform law on the $s$-regular graphs on $[N]$, that $\rho(H)$ is the norm of $A_H$ on $\ind^\perp$, and that $X(H,d)=Z_d(H)/B(s,d)$. This section combines Theorem~\ref{thm:C} and Lemma~\ref{lem:crude} with a spectral property of uniform random regular graphs (Lemma~\ref{lem:spectral-random}). It gives the two statements used in the proofs, for $s$, $d$ and $s-d$ at least $N/\omega$: $X(\cdot,d)$ is close to $1$ in $L^1(\mu_s)$ (Lemma~\ref{lem:hosts}(4)), and $\E_P\log X(\cdot,d)\le o(1)(1+\mathfrak D)$ for every law $P$ at relative entropy at most $\mathfrak D$ from $\mu_s$ (Lemma~\ref{lem:K}).

We first show that a uniform random regular graph has a large spectral gap, with a probability close enough to $1$ to absorb the crude bound of Lemma~\ref{lem:crude}.

\begin{lemma}\label{lem:spectral-random}
For $N$ large and every $1\le s\le D$ with $Ns$ even, $\mu_s\bigl(\rho>2N^{3/4}\bigr)\le\e^{-N^{3/2}/5}$.
\end{lemma}

This is the case of two factors of \cite[Lemma~5.1]{RF}, combined with Proposition~\ref{prop:regular}; we give the proof.

\begin{proof}
For $s=D$ the graph is $K_N$ and $\rho=1$. Let $1\le s\le D-1$ and $p=s/D$. Colour each edge of $K_N$ red with probability $p$, independently, let $F$ be the red graph and $\widetilde A=A_F-p(J-I)$. For a unit vector $x$, $x^\T\widetilde Ax=\sum_{uv}2x_ux_v(\ind_{uv\text{ red}}-p)$ is a sum of independent centred variables with ranges of length $2\abs{x_ux_v}$, and $\sum_{uv}4x_u^2x_v^2\le2(\sum_ux_u^2)^2=2$; by Hoeffding's inequality, $\PP(\abs{x^\T\widetilde Ax}\ge t)\le2\e^{-t^2}$. With the net $\mathcal X$ of Section~\ref{ss:classical},
\[
 \PP\bigl(\norm{\widetilde A}>N^{3/4}\bigr)\le\sum_{y\in\mathcal X}\PP\bigl(\abs{y^\T\widetilde Ay}\ge N^{3/4}/2\bigr)\le2\cdot9^N\e^{-N^{3/2}/4}.
\]
Each $s$-regular graph is the red graph with probability $p_0=p^{sN/2}(1-p)^{(D-s)N/2}$, so the number of $s$-regular graphs $F$ with $\norm{A_F-p(J-I)}>N^{3/4}$ is at most $2\cdot9^N\e^{-N^{3/2}/4}/p_0$. By \eqref{eq:Bentropy} and the mode of the binomial law,
\[
 p_0\,\frac{B(D,s)}c=\Bigl(\binom Ds p^s(1-p)^{D-s}\Bigr)^N\ge(D+1)^{-N}=N^{-N}.
\]
Dividing by $\Nr_s=(1+o(1))B(D,s)$ (Proposition~\ref{prop:regular}), the $\mu_s$-probability of this event is at most $3\cdot9^NN^N\e^{-N^{3/2}/4}/c\le\e^{-N^{3/2}/5}$ for $N$ large, uniformly in $s$. Outside the event, for a unit vector $x\perp\ind$, $\abs{x^\T A_Fx}=\abs{x^\T\widetilde Ax-p}\le N^{3/4}+1$; as $A_F$ maps $\ind^\perp$ into itself, $\rho(F)\le N^{3/4}+1\le2N^{3/4}$.
\end{proof}

\begin{definition}\label{def:typical}
Let $N/\omega\le s\le D$ with $Ns$ even. An $s$-regular graph $H$ on $[N]$ is in $\Asp(s)$ if $\rho(H)>2N^{3/4}$, and \emph{typical} otherwise.
\end{definition}

\begin{lemma}\label{lem:hosts}
There is $N_0$, depending only on the function $\omega$, such that the following holds for $N\ge N_0$, all $N/\omega\le s\le D$ with $Ns$ even, all $s$-regular graphs $H$ and all $d$ with $Nd$ even and $\min\{d,s-d\}\ge N/\omega$:
\begin{enumerate}
\item if $H$ is typical, then $\abs{\log X(H,d)}\le\eps_N$, with $\eps_N=2N^{-1/6}$ as in \eqref{eq:epsN};
\item $X(H,d)\le N^N$;
\item $\mu_s(\Asp(s))\le\e^{-N^{3/2}/5}$;
\item $\E_{\mu_s}\abs{X(\cdot,d)-1}\le\theta_N:=2\eps_N+\e^{-N^{3/2}/5+N\log N}+\e^{-N^{3/2}/5}\longrightarrow0$.
\end{enumerate}
\end{lemma}

\begin{proof}
(1) This is Theorem~\ref{thm:C}. (2) This is Lemma~\ref{lem:crude}. (3) This is Lemma~\ref{lem:spectral-random}.

(4) Split $\E_{\mu_s}\abs{X-1}$ according to the typical hosts, where $\abs{X-1}\le\e^{\eps_N}-1\le2\eps_N$, and the set $\Asp$, where $\abs{X-1}\le N^N+1$ by (2). With (3), this gives the bound.
\end{proof}

The next lemma is the form in which Lemma~\ref{lem:hosts} enters the entropy argument. The probability of the hosts without a spectral gap is small enough to absorb the crude bound (2) on them.

\begin{lemma}\label{lem:K}
Let $N\ge N_0$, $N/\omega\le s\le D$ and $d$ be as in Lemma~\ref{lem:hosts}, and let $P$ be a law on the $s$-regular graphs with $\KL(P\Vert\mu_s)\le\mathfrak D<\infty$ and $X(\cdot,d)>0$ $P$-almost surely. Then
\[
 \E_P\log X(H,d)\le\eps_N+(\mathfrak D+\log2)\,\eta_N,\qquad \eta_N=\frac{5\log N}{N^{1/2}} .
\]
\end{lemma}

Note that $\omega\eps_N\to0$ and $\omega\eta_N\to0$.

\begin{proof}
By Lemma~\ref{lem:hosts}(1) and~(2), pointwise,
\[
 \log X(H,d)\le\eps_N+N\log N\,\ind_{\Asp}(H).
\]
By Lemma~\ref{lem:KL}(2) and Lemma~\ref{lem:hosts}(3), $P(\Asp)\le5(\mathfrak D+\log2)N^{-3/2}$ (if $\mu_s(\Asp)=0$ then $P(\Asp)=0$, as $P\ll\mu_s$). Taking expectations gives the claim.
\end{proof}

%% file: sections/06-chains.tex
\section{Removal chains and the chain rule}\label{sec:chains}

\emph{Notation.} Recall that $X_{j,a}=Z_a/(B(j,a)\e^{u(a)/N})$ on $j$-regular graphs; that $\U$ is the uniform law on the factorizations of type $\dd$, and $G_J$ the union of the factors of the colours of $J$; that $D_J$ is the relative entropy of the law of $G_J$ under $\U$ with respect to $\mu_{s_J}$; that $T_S$ counts the splittings of an $s_S$-regular graph into factors of the colours of $S$, and $f_S=T_S/\Phi_{s_S}(S)$; and that $v=\log(R(\dd)/R_0)$.

This section isolates the two arguments of \cite[Section~3]{B2} that we use several times: the coupling of a process of successive removals with uniform random regular graphs, and the chain rule for the entropy.

\subsection{One removal}
The first lemma compares the graphs before and after the removal of a uniform factor with uniform random regular graphs.
For $1\le e<j\le D$ with $Nj$ and $Ne$ even, let $\pi_{j,e}$ be the uniform law on the pairs $(G,F)$ where $G$ is a $j$-regular graph on $[N]$ and $F$ is an $e$-factor of $G$, when such pairs exist, and let $\pi^{(1)}_{j,e}$ and $\pi^{(2)}_{j,e}$ be the laws of $G$ and of $G\setminus F$. Put
\[
 \delta(j,e)=\TV\bigl(\pi^{(1)}_{j,e},\mu_j\bigr)+\TV\bigl(\pi^{(2)}_{j,e},\mu_{j-e}\bigr).
\]

\begin{lemma}\label{lem:step}
Let $1\le e<j\le D$ with $Nj$ and $Ne$ even.
\begin{enumerate}
\item The law $\pi^{(1)}_{j,e}$ has density $Z_e/\E_{\mu_j}Z_e$ with respect to $\mu_j$. The law $\pi^{(2)}_{j,e}$ has density $Z_e(K_N\setminus H)/\E_{\mu_{j-e}}Z_e(K_N\setminus\cdot)$ at $H$ with respect to $\mu_{j-e}$, and $K_N\setminus H$ has law $\mu_{D-j+e}$ when $H$ has law $\mu_{j-e}$.
\item (Small removals.) For $N$ large, if $1\le e\le\Delta$, $j\ge b$ and $D-j+e\ge b$, then $\delta(j,e)\le2C\bigl(j^{-1-\omega_0}+(D-j+e)^{-1-\omega_0}\bigr)$, with $C$ as in Theorem~\ref{thm:local}.
\item (Large removals.) For $N\ge N_0$, if $\min\{e,j-e\}\ge N/\omega$ and $D-j\ge N/\omega$, then $\delta(j,e)\le4\theta_N$.
\end{enumerate}
\end{lemma}

\begin{proof}
Under the hypotheses of (2) or (3), the proof below shows $\E_{\mu_j}X_{j,e}>0$, so that pairs $(G,F)$ exist and $\pi_{j,e}$ is defined. (1) The first claim holds because $\pi^{(1)}_{j,e}(G)$ is proportional to $Z_e(G)$. For the second, the map $(G,F)\mapsto(G\setminus F,F)$ is a bijection from the pairs counted by $\pi_{j,e}$ onto the pairs $(H,F)$ where $H$ is $(j-e)$-regular and $F$ is an $e$-factor of $K_N\setminus H$, which is $(D-j+e)$-regular; so $\pi^{(2)}_{j,e}(H)$ is proportional to $Z_e(K_N\setminus H)$. The last claim holds because complementation is a bijection.

(2) Let $\eta=\E_{\mu_j}\abs{X_{j,e}-1}$. As $X_{j,e}$ is a constant multiple of $Z_e$, Lemma~\ref{lem:KL}(3) gives $\TV(\pi^{(1)}_{j,e},\mu_j)\le\eta/\E_{\mu_j}X_{j,e}\le\eta/(1-\eta)$, and $\eta\le Cj^{-1-\omega_0}\le\frac12$ by Theorem~\ref{thm:local}, for $N$ large. The same argument with $X_{D-j+e,e}$ under $\mu_{D-j+e}$ bounds the second distance; Theorem~\ref{thm:local} applies since $b\le D-j+e\le D$ and $N(D-j+e)$ is even.

(3) The same argument with $X(\cdot,e)$ and Lemma~\ref{lem:hosts}(4), applied to the hosts of degree $j$, with $\min\{e,j-e\}\ge N/\omega$, and to the hosts of degree $D-j+e\ge N/\omega$, with $\min\{e,D-j\}\ge N/\omega$; for $N$ large $\theta_N\le\frac12$.
\end{proof}

\subsection{Coupled removal chains}
Chaining these comparisons couples a whole sequence of removals with a sequence of uniform random regular graphs; this gives the lower bounds.

\begin{lemma}\label{lem:chain}
Let $j_0>j_1>\dots>j_m\ge1$ with every $Nj_t$ even, put $e_t=j_{t-1}-j_t$, and let $\nu_0$ be a law on the $j_0$-regular graphs on $[N]$. Assume that $\pi_{j_{t-1},e_t}$ is defined for every $t$ (by Lemma~\ref{lem:step}, this holds under the hypotheses of its part (2) or (3)). Consider the process: $G_0$ has law $\nu_0$; for $t=1,\dots,m$, if $Z_{e_t}(G_{t-1})=0$ the process fails, and otherwise $F_t$ is a uniform $e_t$-factor of $G_{t-1}$, given the past, and $G_t=G_{t-1}\setminus F_t$. This process can be constructed on a probability space that carries random graphs $R_0,\dots,R_m$ with $R_t$ of law $\mu_{j_t}$ for each $t$, such that
\[
 \PP\bigl(\text{the process fails, or }G_t\ne R_t\text{ for some }t\bigr)\le\TV(\nu_0,\mu_{j_0})+\sum_{t=1}^m\delta(j_{t-1},e_t).
\]
\end{lemma}

\begin{proof}
This is the construction of the proof of \cite[Proposition~3.6]{B2}. Couple $R_0$ maximally with $G_0$. For $t=1,\dots,m$, given everything constructed so far: take $\hat G_t$ with law $\pi^{(1)}_{j_{t-1},e_t}$, maximally coupled with $R_{t-1}$ (using fresh randomness and the maximal coupling of Section~\ref{ss:classical}); take $\hat F_t$ uniform among the $e_t$-factors of $\hat G_t$, with fresh randomness, so that $(\hat G_t,\hat F_t)$ has law $\pi_{j_{t-1},e_t}$; and take $R_t$ with law $\mu_{j_t}$, maximally coupled with $\hat G_t\setminus\hat F_t$. If $G_{t-1}=\hat G_t$, the process uses $F_t=\hat F_t$; otherwise it draws $F_t$ with fresh randomness. In both cases, given the past of the process, $F_t$ is uniform among the $e_t$-factors of $G_{t-1}$, so the process has the right law; and $\hat G_t$ has an $e_t$-factor, so the process does not fail at step $t$ when $G_{t-1}=\hat G_t$. If $G_{t-1}=R_{t-1}=\hat G_t$ and $R_t=\hat G_t\setminus\hat F_t$, then $G_t=R_t$. Hence the probability of the event in the statement is at most
\[
 \PP(G_0\ne R_0)+\sum_{t=1}^m\Bigl(\PP(\hat G_t\ne R_{t-1})+\PP(R_t\ne\hat G_t\setminus\hat F_t)\Bigr)=\TV(\nu_0,\mu_{j_0})+\sum_{t=1}^m\delta(j_{t-1},e_t).\qedhere
\]
\end{proof}

We shall use the following elementary fact: if $x_1,\dots,x_n>0$ and $\sum_t\abs{x_t-1}\le\delta\le\frac12$, then $\abs{\log\prod_tx_t}\le2\delta$, since $\abs{\log x}\le2\abs{x-1}$ for $\abs{x-1}\le\frac12$.

\subsection{The chain rule}
The upper bounds rest on the chain rule for the entropy of $\U$: revealing the factors in a suitable order bounds $v$ by expectations of the variables $X$ and $f$, up to the relative entropy of the first union revealed.

\begin{lemma}\label{lem:chainrule}
Let $\dd$ be admissible with $R(\dd)>0$, let $I\subset[r]$ with $1\le s_I\le D-1$, and let $S_1\subset I$ and $S_2\subset[r]\setminus I$ be nonempty. Order the colours of $I\setminus S_1$ as $i_1,\dots,i_p$ and those of $([r]\setminus I)\setminus S_2$ as $i'_1,\dots,i'_q$, and put $J_t=I\setminus\{i_1,\dots,i_{t-1}\}$ and $J'_t=([r]\setminus I)\setminus\{i'_1,\dots,i'_{t-1}\}$. Then
\begin{multline*}
 v+D_I\le\sum_{t=1}^p\E_\U\log X_{s_{J_t},d_{i_t}}(G_{J_t})+\sum_{t=1}^q\E_\U\log X_{s_{J'_t},d_{i'_t}}(G_{J'_t})\\
 +\E_\U\log f_{S_1}(G_{S_1})+\E_\U\log f_{S_2}(G_{S_2})+\frac1N\sum_{i\in S_1\cup S_2}\abs{u(d_i)}+o(1),
\end{multline*}
where the term $o(1)$ is $\log(\Nr_{s_I}/B(D,s_I))$, which is $o(1)$ uniformly by Proposition~\ref{prop:regular}.
\end{lemma}

All the variables in the expectations are positive under $\U$, since $G_{J_t}$ contains the factor of colour $i_t$, and similarly for the others.

\begin{proof}
We follow the proof of \cite[Proposition~3.8]{B2}. The entropy of $\U$ is $\log R(\dd)$. Reveal, in this order: $G_I$; the factors of the colours $i_1,\dots,i_p$, one at a time, each inside the current union $G_{J_t}$; the list of factors of the colours of $S_1$ inside $G_{S_1}$; then, inside $G_{[r]\setminus I}=K_N\setminus G_I$, the factors of $i'_1,\dots,i'_q$ one at a time, inside $G_{J'_t}$; and the list of factors of $S_2$ inside $G_{S_2}$. By the chain rule and the facts on entropy of Section~\ref{ss:classical}: $\Ent(G_I)=\log\Nr_{s_I}-D_I$; the factor of colour $i_t$, given what was revealed before, is a $d_{i_t}$-factor of $G_{J_t}$, so its conditional entropy is at most $\E_\U\log Z_{d_{i_t}}(G_{J_t})$; the list of $S_1$ has at most $T_{S_1}(G_{S_1})$ values; and similarly on the other side. Write $\log Z_{d}(G_J)=\log B(s_J,d)+u(d)/N+\log X_{s_J,d}(G_J)$ and $\log T_S=\log\Phi_{s_S}(S)+\log f_S$. By Lemma~\ref{lem:telescope} for $(J,S)=(I,S_1)$ and $([r]\setminus I,S_2)$, the terms $\log B$ and $\log\Phi$ add up to $\log\Phi_{s_I}(I)+\log\Phi_{D-s_I}([r]\setminus I)$, and with $\log\Nr_{s_I}=\log B(D,s_I)+o(1)$ and the second identity of Lemma~\ref{lem:telescope} we get $\log\Phi(\dd)+o(1)$. The terms $u(d)/N$ give $\frac1N\sum_{i\notin S_1\cup S_2}u(d_i)$. Hence
\[
 \log R(\dd)\le\log\Phi(\dd)-D_I+\frac1N\sum_{i\notin S_1\cup S_2}u(d_i)+\sum\E_\U\log X+\E_\U\log f_{S_1}+\E_\U\log f_{S_2}+o(1),
\]
and subtracting $\log R_0$ gives the lemma.
\end{proof}

When the removed colour is small, the expectations are bounded as in \cite[Lemma~3.7]{B2}:

\begin{lemma}\label{lem:smallterm}
Let $J\subset[r]$ with $b\le j=s_J\le D-1$, and let $i\in J$ be a colour with $e=d_i\le\Delta$ and $j-e\ge1$. Then, for $N$ large, $\E_\U\log X_{j,e}(G_J)\le D_J/p_j+Cj^{-1-\omega_0}$.
\end{lemma}

\begin{proof}
Apply Lemma~\ref{lem:KL}(1) with $P=\mathcal L_\U(G_J)$, $Q=\mu_j$ and $g=X_{j,e}^{p_j}$, and Theorem~\ref{thm:local}: $p_j\E_\U\log X_{j,e}(G_J)\le D_J+\log(1+Cp_jj^{-1-\omega_0})\le D_J+Cp_jj^{-1-\omega_0}$.
\end{proof}

In a sequence of removals the current degrees are pairwise distinct; so if they are all at least $b$, Lemma~\ref{lem:smallterm} gives, for the small removals of one sequence, a total at most
\begin{equation}\label{eq:sumsmall}
 \Bigl(\max_JD_J\Bigr)\sum_{j\ge b}j^{-1-\epsilon_0}+C\sum_{j\ge b}j^{-1-\omega_0}=o(1)\Bigl(1+\max_JD_J\Bigr),
\end{equation}
the maximum being over the current unions $J$ of the sequence.

%% file: sections/07-proof-a.tex
\section{Proof of Theorem~\ref{thm:A}(a)}\label{sec:proof-a}

\emph{Plan.} We fix two large colours $L$ and $L'$. For the lower bound, we take a uniform factor of colour $L'$ and remove the other colours one at a time from its complement, the small ones first, the factor of colour $L$ being what remains; Lemma~\ref{lem:chain} couples this process with uniform random regular graphs, on which Theorem~\ref{thm:local} and Lemma~\ref{lem:hosts} show that the removals multiply the count by $1+o(1)$ in total. For the upper bound, the chain rule (Lemma~\ref{lem:chainrule}), with $L$ and $L'$ kept until the end on the two sides, Lemma~\ref{lem:smallterm} for the small colours and Lemma~\ref{lem:K} for the large ones bound $v$ in terms of the largest relative entropy $M$ of the unions involved; comparing with the lower bound gives $M=o(1)$, then $v\le o(1)$. Recall that $R_0=\Phi(\dd)\exp(\frac1N\sum_iu(d_i))$ and $v=\log(R(\dd)/R_0)$.

Let $\dd$ be an admissible list in which every degree is at most $\Delta$ or at least $N/\omega$. If at most two degrees are larger than $\Delta$, \eqref{eq:main} holds by Theorem~\ref{thm:B2main}(i). We assume from now on that the set $\mathcal G$ of large colours has $\ell=\abs{\mathcal G}\ge3$ elements; then $\ell N/\omega\le D$, so $\ell<\omega$. All other colours are small. Fix two distinct large colours $L$ and $L'$, and let $N$ be large, depending only on $\Delta$ and $\omega$.

\subsection{Lower bound}
Consider the following process.
\begin{enumerate}
\item[(0)] Choose a uniform $d_{L'}$-factor $F_{L'}$ of $K_N$, among $n_0=\Nr_{d_{L'}}=(1+o(1))B(D,d_{L'})$ (Proposition~\ref{prop:regular}). The graph $G_0=K_N\setminus F_{L'}$ has exactly the law $\mu_{D-d_{L'}}$.
\item[(1)] Remove from $G_0$ the small colours one at a time, then the large colours of $\mathcal G\setminus\{L,L'\}$ one at a time, each time taking a uniform factor of the required degree of the current graph, as in Lemma~\ref{lem:chain}. Let $i_1,\dots,i_m$ be the colours in the order of removal, $e_t=d_{i_t}$, and $G_t$, of degree $j_t$, the graph after step $t$.
\item[(2)] The final graph $G_m$ is $d_L$-regular; it is taken as the factor of colour $L$.
\end{enumerate}
Let $Y=n_0\prod_{t=1}^mZ_{e_t}(G_{t-1})$, and $Y=0$ if the process fails. Every factorization of type $\dd$ is produced by exactly one trajectory, whose probability is $1/Y$; hence $\E Y=R(\dd)$. By Lemma~\ref{lem:telescope} with $J=[r]\setminus\{L'\}$ and $S=\{L\}$, then its second identity with $J=\{L'\}$, and since $\Phi_{d_L}(\{L\})=\Phi_{d_{L'}}(\{L'\})=1$ and $\abs{u(d_L)+u(d_{L'})}/N\le1/(2N)$,
\begin{equation}\label{eq:Ya}
 \frac Y{R_0}=(1+o(1))\prod_{t=1}^mX_t,\qquad X_t=X_{j_{t-1},e_t}(G_{t-1}),
\end{equation}
the factor $1+o(1)$ being deterministic.

\emph{The steps.} At a small step, $j_{t-1}\ge s_{\mathcal G\setminus\{L'\}}+e_t\ge b$ and $D-j_t\ge d_{L'}\ge b$. At a large step, $e_t\ge N/\omega$, $j_{t-1}-e_t\ge d_L\ge N/\omega$ and $D-j_{t-1}\ge d_{L'}\ge N/\omega$. The current degrees $j_{t-1}$ are pairwise distinct, and so are the degrees $D-j_t$. By Lemma~\ref{lem:step}, the sum of $\delta(j_{t-1},e_t)$ over the small steps is at most $4C\sum_{j\ge b}j^{-1-\omega_0}=o(1)$, and over the at most $\omega$ large steps it is at most $4\omega\theta_N=o(1)$; indeed $\omega\theta_N\to0$, because $\omega\eps_N=C_1\omega^3N^{-1/4}\to0$ and $\omega$ times each exponential term of $\theta_N$ tends to $0$. Since $G_0$ has law $\mu_{j_0}$, Lemma~\ref{lem:chain} provides graphs $R_t$ of law $\mu_{j_t}$ such that the event $\mathcal E$ that the process does not fail and $G_t=R_t$ for all $t$ has probability $1-o(1)$.

\emph{Typical value of $Y$.} On $\mathcal E$, $X_t=X_{j_{t-1},e_t}(R_{t-1})$ for every $t$. For the small steps, $\E\sum_t\abs{X_{j_{t-1},e_t}(R_{t-1})-1}\le C\sum_{j\ge b}j^{-1-\omega_0}=o(1)$ by Theorem~\ref{thm:local}. For each large step, $R_{t-1}$ is typical (Definition~\ref{def:typical}) with probability at least $1-\e^{-N^{3/2}/5}-\e^{-\psi N/\log^6N}$ by Lemma~\ref{lem:hosts}(4), and then $\abs{\log X_t}\le\eps_N+\frac1{4N}$ by Lemma~\ref{lem:hosts}(1). Hence there is $\delta_N\to0$, depending only on $\Delta$, $\omega$ and $N$, such that with probability at least $1-\delta_N$: $\mathcal E$ holds, $\sum_{\text{small }t}\abs{X_t-1}\le\delta_N$, and every large step has $\abs{\log X_t}\le\eps_N+\frac1{4N}$. On this event, by \eqref{eq:Ya} and the elementary fact of Section~\ref{sec:chains},
\[
 \Bigl|\log\frac Y{R_0}\Bigr|\le o(1)+2\delta_N+\omega\Bigl(\eps_N+\frac1{4N}\Bigr)=o(1).
\]
Therefore $R(\dd)/R_0=\E[Y/R_0]\ge\E\min(Y/R_0,1)\ge1-o(1)$, that is, $v\ge-o(1)$. In particular $R(\dd)>0$.

\subsection{Upper bound}
Let
\[
 \Fa=\bigl\{I\subset[r]:\ L\in I,\ L'\notin I\bigr\},\qquad M=\max_{I\in\Fa}D_I .
\]
The family $\Fa$ is nonempty, and for $I\in\Fa$ we have $1\le s_I\le D-1$. If $J\in\Fa$ or $[r]\setminus J\in\Fa$, then $D_J\le M$, because $D_J=D_{[r]\setminus J}$.

Let $I\in\Fa$. Apply Lemma~\ref{lem:chainrule} with $S_1=\{L\}$ and $S_2=\{L'\}$, removing inside $G_I$ first the small colours of $I$ and then its large colours other than $L$, and inside $G_{[r]\setminus I}$ first the small colours of $[r]\setminus I$ and then its large colours other than $L'$. The current unions $J_t$ satisfy $L\in J_t\subset I$, so $J_t\in\Fa$; the current unions $J'_t$ satisfy $L'\in J'_t\subset[r]\setminus I$, so $[r]\setminus J'_t\in\Fa$. Hence all of them have $D_J\le M$, and degree at least $\min\{d_L,d_{L'}\}\ge b$. Since $T_{\{L\}}=T_{\{L'\}}=1=\Phi_{d_L}(\{L\})=\Phi_{d_{L'}}(\{L'\})$, the terms $f_{S_1}$ and $f_{S_2}$ vanish in the logarithm.
\begin{itemize}
\item For the small removals, Lemma~\ref{lem:smallterm} and \eqref{eq:sumsmall}, applied to each of the two sequences, give a total at most $o(1)(1+M)$.
\item At a large removal of a colour of degree $e$ from $G_J$, $J$ of degree $j$, we have $N/\omega\le j\le D$ and $\min\{e,j-e\}\ge N/\omega$, because the remaining set contains $L$ or $L'$. Since $\mathcal L_\U(G_J)$ has relative entropy $D_J\le M$ with respect to $\mu_j$, Lemma~\ref{lem:K} gives $\E_\U\log X_{j,e}(G_J)\le\eps_N+\frac1{4N}+(M+\log2)\eta_N$. There are fewer than $2\omega$ large removals, and $\omega(\eps_N+\eta_N+\frac1N)\to0$; so their total is $o(1)(1+M)$.
\item The terms $u$ of $L$ and $L'$ contribute at most $1/(2N)$.
\end{itemize}
Lemma~\ref{lem:chainrule} gives $v+D_I\le o(1)(1+M)$ for every $I\in\Fa$. Taking for $I$ a set that attains $M$, we get $M(1-o(1))\le-v+o(1)\le o(1)$, by the lower bound. Hence $M=o(1)$, and then $v\le o(1)$.

With the lower bound, $v=o(1)$, which is \eqref{eq:main}. All the terms $o(1)$ depend only on $\Delta$, $\omega$ and $N$. Together with Theorem~\ref{thm:B2main}, this proves Theorem~\ref{thm:A}(a). \qed

\begin{remark}\label{rem:proof-a}
The proof uses Theorem~\ref{thm:B2main} only for the lists with at most two degrees larger than $\Delta$. For these lists the argument above also works, with no large removal, when two large colours exist; this is the argument of \cite[Section~3.6]{B2} for two large colours.
\end{remark}

%% file: sections/08-proof-b.tex
\section{Proof of Theorem~\ref{thm:A}(b)}\label{sec:proof-b}

\emph{Notation and plan.} Recall that a degree is large if it is at least $N/\omega$, small if it is at most $\Delta$, and intermediate if it lies in $(\Delta,N/\omega)$; $f_S=T_S/\Phi_{s_S}(S)$ measures the number of ways to split an $s_S$-regular graph into factors of the colours of $S$; $D_I$ is the relative entropy of the union $G_I$ under $\U$ with respect to $\mu_{s_I}$, and $v=\log(R/R_0)$. In case (b), the intermediate colours have total degree at most $\frac12N^{1/100}$, so that, with a block of small colours, they form a list to which the second-moment estimate (Proposition~\ref{prop:blocks}) applies; this list is kept until the end on one side of the argument. On the other side we keep the at most two large colours: one large colour costs nothing, and two large colours amount to the factors of one large degree of a random regular graph, controlled by Lemma~\ref{lem:K}. When there is no large colour, a second block takes its place, as in \cite[Sections~3.3--3.5]{B2}.

\subsection{Reduction and notation}
Let $\dd$ be an admissible list with at most two large degrees, in which the intermediate degrees add up to at most $\frac12N^{1/100}$. If no degree is intermediate, at most two degrees are larger than $\Delta$, and Theorem~\ref{thm:B2main}(i) applies.

We assume from now on that the set $E$ of intermediate colours is nonempty, and put $\sigma=s_E\le\frac12N^{1/100}$; then $\abs E\le\sigma$. Let $\Gamma$ be the set of large colours, with $\abs\Gamma\le2$, let $S$ be the set of small colours, and, if $\Gamma\ne\varnothing$, put $g=s_\Gamma\ge N/\omega$ and $s'=D-g=\sigma+s_S$.

\emph{Blocks.} When $s_S\ge N^{1/10}/2$, we define blocks as in \cite[Section~3.3]{B2}. For $1\le a\le\Delta$ let $n_a$ be the number of small colours of degree $a$, and let $s^*$ maximise $an_a$. Then $s^*n_{s^*}\ge s_S/\Delta$, so $n_{s^*}\ge N^{1/10}/(2\Delta^2)$. Put $k=\lceil b/s^*\rceil$ and $\beta=ks^*\in[b,b+\Delta)$; since $k\le b$, for $N$ large $3k\le3b\le n_{s^*}$. A \emph{block} is a set of $k$ small colours of degree $s^*$; its total degree is $\beta$, and $N\beta$ is even; since $n_{s^*}\ge3k$, any two disjoint blocks can be completed by a third block disjoint from both. A \emph{mixed list} is the union of $E$ and a block. For $N$ large,
\begin{equation}\label{eq:mixed}
 b\le\sigma+\beta\le\sigma+2\beta\le\tfrac12N^{1/100}+2b+2\Delta\le N^{1/100}.
\end{equation}

Three facts are used repeatedly.
\begin{enumerate}
\item[(P1)] If $\Gamma=\{L\}$, then $T_\Gamma=1=\Phi_g(\Gamma)$, so $f_\Gamma=1$. If $\Gamma=\{L,L'\}$, then for a $g$-regular graph $H$, $T_\Gamma(H)=Z_{d_{L'}}(H)$, since the factor of colour $L$ is the complement in $H$ of the factor of colour $L'$; and $\Phi_g(\Gamma)=B(g,d_{L'})$. Hence $f_\Gamma(H)=X(H,d_{L'})$.
\item[(P2)] For every set $E'$ of at most $3b$ colours, $\frac1N\sum_{i\in\Gamma\cup E\cup E'}\abs{u(d_i)}\le(2+\sigma+3b)/(4N)=o(1)$. This applies to the colours of at most three blocks.
\item[(P3)] By \eqref{eq:mixed}, Proposition~\ref{prop:blocks}(1) applies to $f_{E'}$ for every block or mixed list $E'$, and Proposition~\ref{prop:blocks}(2) to a mixed list and a block disjoint from it; Proposition~\ref{prop:smalllists} applies to the colours of a mixed list, alone or together with a disjoint block.
\end{enumerate}

\subsection{One or two large colours, few small colours}
Assume $\Gamma\ne\varnothing$ and $s'\le N^{1/10}$. A factorization of type $\dd$ is a list of edge-disjoint factors of the colours of $[r]\setminus\Gamma$ in $K_N$, with union an $s'$-regular graph $H$, followed by a splitting of $K_N\setminus H$ into the factors of the colours of $\Gamma$. Hence
\[
 R(\dd)=\sum_HT_{[r]\setminus\Gamma}(H)\,T_\Gamma(K_N\setminus H),
\]
the sum being over the $s'$-regular graphs $H$ on $[N]$. We show that $T_\Gamma(K_N\setminus H)=(1+o(1))\Phi_g(\Gamma)$, uniformly in $H$. If $\abs\Gamma=1$ this holds with equality by (P1). Let $\Gamma=\{L,L'\}$, fix $H$ and let $G=K_N\setminus H$, which is $g$-regular with $g\ge D-N^{1/10}$.
\begin{itemize}
\item On $\ind^\perp$, $A_G=J-I-A_H$ acts as $-I-A_H$, whose eigenvalues are $-1-\mu_i(H)$; hence $\rho(G)\le s'+1\le2N^{1/10}\le2N^{3/4}$.
\item Theorem~\ref{thm:C} applies, since $\min\{d_{L'},g-d_{L'}\}=\min\{d_{L'},d_L\}\ge N/\omega$. So $T_\Gamma(G)=Z_{d_{L'}}(G)=(1+o(1))B(g,d_{L'})=(1+o(1))\Phi_g(\Gamma)$.
\end{itemize}
By Proposition~\ref{prop:smalllists}, applied to the degrees of the colours of $[r]\setminus\Gamma$, which are positive, with every $Nd_i$ even and total $s'\le N^{1/10}$, the number of lists of edge-disjoint factors of these colours is $\sum_HT_{[r]\setminus\Gamma}(H)=(1+o(1))B(D,s')\Phi_{s'}([r]\setminus\Gamma)$. By the second identity of Lemma~\ref{lem:telescope} for $J=[r]\setminus\Gamma$,
\[
 R(\dd)=(1+o(1))\,B(D,s')\,\Phi_{s'}([r]\setminus\Gamma)\,\Phi_g(\Gamma)=(1+o(1))\,\Phi(\dd).
\]
Finally $r\le s'+2$, so $\abs{\frac1N\sum_iu(d_i)}\le(s'+2)/(4N)=o(1)$, and \eqref{eq:main} holds. This case uses neither Proposition~\ref{prop:blocks} nor Lemmas~\ref{lem:hosts} and~\ref{lem:K}.

\subsection{One or two large colours, many small colours}
Assume $\Gamma\ne\varnothing$ and $s'>N^{1/10}$. Then $s_S=s'-\sigma\ge N^{1/10}-\frac12N^{1/100}\ge N^{1/10}/2$, so blocks are defined.

\emph{Family.} Let
\[
 \Ib=\bigl\{I\subset[r]:\ \Gamma\subset I,\ I\cap E=\varnothing,\ [r]\setminus I\text{ contains a block}\bigr\},\qquad M_\flat=\max_{I\in\Ib}D_I .
\]
The family is nonempty: it contains $\Gamma$ and $[r]\setminus(E\cup E')$ for every block $E'$. For $I\in\Ib$, $g\le s_I\le D-\sigma-\beta$, so $b\le s_I\le D-b$. If $J\in\Ib$ or $[r]\setminus J\in\Ib$, then $D_J\le M_\flat$.

\emph{Lower bound.} Fix a block $E_1$ and the mixed list $\tilde E_1=E\cup E_1$. Consider the following process, which is that of \cite[Proposition~3.6]{B2} with $\tilde E_1$ as initial list and $\Gamma$ as final list.
\begin{enumerate}
\item[(0)] Choose a uniform list of edge-disjoint factors of the colours of $\tilde E_1$ in $K_N$. By (P3), there are $n_0=(1+o(1))B(D,\sigma+\beta)\Phi_{\sigma+\beta}(\tilde E_1)$ such lists. Let $G_0=K_N\setminus G_{\tilde E_1}$, of degree $j_0=D-\sigma-\beta$.
\item[(1)] Remove from $G_0$ the colours of $S\setminus E_1$, which are small, one at a time, as in Lemma~\ref{lem:chain}; let $e_t$ be the degree removed at step $t$ and $G_t$, of degree $j_t$, the graph after step $t$.
\item[(2)] The final graph $G_m$ is $g$-regular; it is split into the factors of the colours of $\Gamma$ in $T_\Gamma(G_m)$ ways.
\end{enumerate}
Let $Y=n_0\prod_{t=1}^mZ_{e_t}(G_{t-1})\cdot T_\Gamma(G_m)$, and $Y=0$ on failure. Each trajectory has probability $1/(n_0\prod_tZ_{e_t}(G_{t-1}))$ and is completed into $T_\Gamma(G_m)$ factorizations, each factorization arising exactly once; so $\E Y=R(\dd)$. By Lemma~\ref{lem:telescope} with $J=[r]\setminus\tilde E_1$ and $S=\Gamma$, then its second identity with $J=\tilde E_1$, and by (P2),
\[
 \frac Y{R_0}=(1+o(1))\prod_{t=1}^mX_t\cdot f_\Gamma(G_m),\qquad X_t=X_{j_{t-1},e_t}(G_{t-1}),
\]
the factor $1+o(1)$ being deterministic.

The law of $G_{\tilde E_1}$ has density $f_{\tilde E_1}/\E_{\mu_{\sigma+\beta}}f_{\tilde E_1}$ with respect to $\mu_{\sigma+\beta}$; by (P3), Proposition~\ref{prop:blocks}(1) and Lemma~\ref{lem:KL}(3) give $\TV(\mathcal L(G_{\tilde E_1}),\mu_{\sigma+\beta})=o(1)$, and by complementation $\TV(\mathcal L(G_0),\mu_{j_0})=o(1)$. At each step, $e_t\le\Delta$, $j_{t-1}\ge g+e_t\ge b$ and $D-j_t\ge\sigma+\beta\ge b$, because the complement of $G_t$ contains $G_{\tilde E_1}$; the degrees $j_{t-1}$ are pairwise distinct, and so are the $D-j_t$. By Lemma~\ref{lem:step}(2), $\sum_t\delta(j_{t-1},e_t)\le2C\sum_t\bigl(j_{t-1}^{-1-\omega_0}+(D-j_t)^{-1-\omega_0}\bigr)\le4C\sum_{j\ge b}j^{-1-\omega_0}=o(1)$. By Lemma~\ref{lem:chain}, there are graphs $R_t$ of law $\mu_{j_t}$ such that the event $\mathcal E$ that the process does not fail and $G_t=R_t$ for all $t$ has probability $1-o(1)$.

On $\mathcal E$, as in Section~\ref{sec:proof-a}, $\sum_t\abs{X_t-1}\to0$ in probability, uniformly. If $\abs\Gamma=1$, then $f_\Gamma(G_m)=1$. If $\Gamma=\{L,L'\}$, then $G_m=R_m$ has law $\mu_g$ and $f_\Gamma(G_m)=X(R_m,d_{L'})$ by (P1); as $g\ge N/\omega$ and $\min\{d_{L'},g-d_{L'}\}\ge N/\omega$, Lemma~\ref{lem:hosts}(1),(4) shows that $\abs{\log X(R_m,d_{L'})}\le\eps_N$ with probability at least $1-\e^{-N^{3/2}/5}-\e^{-\psi N/\log^6N}$. Hence $\abs{\log(Y/R_0)}=o(1)$ with probability $1-o(1)$, and as in Section~\ref{sec:proof-a}, $R(\dd)\ge(1-o(1))R_0$, that is, $v\ge-o(1)$.

\emph{Upper bound.} Let $I\in\Ib$, let $E_b\subset[r]\setminus I$ be a block, and $E_2=E\cup E_b\subset[r]\setminus I$. Apply Lemma~\ref{lem:chainrule} with $S_1=\Gamma$ and $S_2=E_2$, removing the colours of $I\setminus\Gamma$ inside $G_I$, and those of $([r]\setminus I)\setminus E_2$ inside $G_{[r]\setminus I}$, in any order. All these colours are small, because $I\cap E=\varnothing$, $E\subset E_2$ and $\Gamma\subset I$.
\begin{itemize}
\item The current unions $J_t$ satisfy $\Gamma\subset J_t\subset I$; then $J_t\cap E=\varnothing$ and $[r]\setminus J_t\supset E_b$, so $J_t\in\Ib$, and $s_{J_t}\ge g+1\ge b$. The current unions $J'_t$ satisfy $E_2\subset J'_t\subset[r]\setminus I$; their complements contain $\Gamma$, are disjoint from $E$, and have complement $J'_t\supset E_b$, so $[r]\setminus J'_t\in\Ib$; and $s_{J'_t}\ge\sigma+\beta+1\ge b$. By Lemma~\ref{lem:smallterm} and \eqref{eq:sumsmall}, the terms $\E_\U\log X$ add up to at most $o(1)(1+M_\flat)$.
\item The terms $u$ of $S_1\cup S_2=\Gamma\cup E\cup E_b$ contribute $o(1)$ by (P2).
\item If $\abs\Gamma=1$, then $\log f_\Gamma=0$. If $\Gamma=\{L,L'\}$: the set $\Gamma$ belongs to $\Ib$, since $[r]\setminus\Gamma\supset E\cup E_b$; so $\mathcal L_\U(G_\Gamma)$ has relative entropy $D_\Gamma\le M_\flat$ with respect to $\mu_g$, and by (P1) and Lemma~\ref{lem:K}, with $s=g$ and $d=d_{L'}$,
\[
 \E_\U\log f_\Gamma(G_\Gamma)=\E_\U\log X(G_\Gamma,d_{L'})\le\eps_N+(M_\flat+\log2)\eta_N=o(1)(1+M_\flat).
\]
\item The set $[r]\setminus E_2$ belongs to $\Ib$: it contains $\Gamma$, is disjoint from $E$, and its complement $E_2$ contains the block $E_b$. Hence $D_{E_2}=D_{[r]\setminus E_2}\le M_\flat$. By Lemma~\ref{lem:KL}(1) with $P=\mathcal L_\U(G_{E_2})$, $Q=\mu_{\sigma+\beta}$ and, as the function of that lemma, $f_{E_2}^2$, which is positive under $\U$, and by Proposition~\ref{prop:blocks}(1),
\[
 \E_\U\log f_{E_2}(G_{E_2})=\tfrac12\E_\U\log f_{E_2}^2\le\tfrac12\bigl(D_{E_2}+\log\E_{\mu_{\sigma+\beta}}f_{E_2}^2\bigr)\le\tfrac12M_\flat+o(1).
\]
\end{itemize}
Lemma~\ref{lem:chainrule} gives $v+D_I\le\frac12M_\flat+o(1)(1+M_\flat)$ for every $I\in\Ib$. Taking for $I$ a set that attains $M_\flat$, we get $\frac12M_\flat(1-o(1))\le-v+o(1)\le o(1)$. Hence $M_\flat=o(1)$, and then $v\le o(1)$. With the lower bound, $v=o(1)$.

\subsection{No large colour}
Assume $\Gamma=\varnothing$. Then $s_S=D-\sigma\ge D/2$, so blocks are defined. We follow \cite[Sections~3.3--3.5]{B2}, with the set $E$ of intermediate colours in the place of the set of colours of degree in $(\Delta,b)$ there; only \eqref{eq:mixed} is needed. Let
\[
 \mathcal I=\bigl\{I\subset[r]:\ I\text{ and }[r]\setminus I\text{ each contain a block, and }E\subset I\text{ or }E\subset[r]\setminus I\bigr\},\qquad M=\max_{I\in\mathcal I}D_I .
\]
This family is nonempty and stable under complementation, and $b\le\beta\le s_I\le D-\beta$ for $I\in\mathcal I$.

\emph{Lower bound.} Fix two disjoint blocks $E_1,E_2$, and the mixed list $\tilde E_1=E\cup E_1$. Run the process of the previous subsection with $E_2$ in the place of $\Gamma$: step~(0) chooses a uniform list of edge-disjoint factors of the colours of $\tilde E_1$, among $n_0=(1+o(1))B(D,\sigma+\beta)\Phi_{\sigma+\beta}(\tilde E_1)$; step~(1) removes the colours of $S\setminus(E_1\cup E_2)$, which are small, one at a time from $G_0=K_N\setminus G_{\tilde E_1}$; the final graph $G_m$ is $\beta$-regular, and is split into the factors of the colours of $E_2$ in $T_{E_2}(G_m)$ ways. With $Y=n_0\prod_tZ_{e_t}(G_{t-1})\cdot T_{E_2}(G_m)$, we have $\E Y=R(\dd)$, and, by Lemma~\ref{lem:telescope} with $J=[r]\setminus\tilde E_1$ and $S=E_2$, then its second identity with $J=\tilde E_1$, and by (P2), $Y/R_0=(1+o(1))\prod_tX_t\cdot f_{E_2}(G_m)$, deterministically. The steps satisfy $j_{t-1}\ge\beta+e_t\ge b$ and $D-j_t\ge\sigma+\beta\ge b$, and the $j_{t-1}$, as well as the $D-j_t$, are pairwise distinct; so $\sum_t\delta(j_{t-1},e_t)=o(1)$ as in the previous subsection. As there, $\TV(\mathcal L(G_0),\mu_{j_0})=o(1)$ by (P3), Proposition~\ref{prop:blocks}(1) and Lemma~\ref{lem:KL}(3), and by Lemma~\ref{lem:chain} there are graphs $R_t$ of law $\mu_{j_t}$ such that, with probability $1-o(1)$, the process does not fail, $G_t=R_t$ for all $t$, and $\sum_t\abs{X_t-1}$ is small; moreover $G_m=R_m$ has law $\mu_\beta$, and $\E_{\mu_\beta}\abs{f_{E_2}-1}=o(1)$ by (P3), so $f_{E_2}(G_m)\to1$ in probability. Hence $v\ge-o(1)$.

\emph{Upper bound, first order of revelation.} Let $I\in\mathcal I$ attain $M$. Since $\mathcal I$ is stable under complementation and $D_I=D_{[r]\setminus I}$, we may assume $E\subset I$. Let $E_1\subset I$ and $E_2\subset[r]\setminus I$ be blocks, and $\tilde E_1=E\cup E_1\subset I$. Apply Lemma~\ref{lem:chainrule} with $S_1=\tilde E_1$ and $S_2=E_2$; the removed colours are small, since $E\subset\tilde E_1$. The current unions $J_t$ satisfy $\tilde E_1\subset J_t\subset I$, so $J_t$ contains $E$ and a block, and $[r]\setminus J_t\supset E_2$; the current unions $J'_t$ satisfy $E_2\subset J'_t\subset[r]\setminus I$, and $[r]\setminus J'_t\supset I\supset\tilde E_1$. So all of them belong to $\mathcal I$, with degrees in $[b,D-1]$. By Lemma~\ref{lem:smallterm}, \eqref{eq:sumsmall} and (P2),
\begin{equation}\label{eq:first-order}
 v+M\le\E_\U\log f_{\tilde E_1}(G_{\tilde E_1})+\E_\U\log f_{E_2}(G_{E_2})+o(1)(1+M).
\end{equation}

\emph{Upper bound, second order of revelation.} Let $E_3$ be a block disjoint from $\tilde E_1\cup E_2$; it exists since $n_{s^*}\ge3k$. Let $\mathcal L$ be the list of the factors of the colours of $\tilde E_1\cup E_2$ under $\U$, let $\Qlaw$ be the uniform law on the lists of edge-disjoint factors of these colours in $K_N$, and $K=\KL(\mathcal L_\U(\mathcal L)\Vert\Qlaw)$. Reveal $\mathcal L$; then the colours of $[r]\setminus(\tilde E_1\cup E_2\cup E_3)$, which are small, one at a time inside $K_N\setminus G_{\tilde E_1\cup E_2}$; and finally the list of the factors of $E_3$ inside $G_{E_3}$. The entropy of $\mathcal L$ is $\log n_1-K$, where, by (P3), $n_1=(1+o(1))B(D,\sigma+2\beta)\Phi_{\sigma+2\beta}(\tilde E_1\cup E_2)$ is the number of such lists. The current unions $G_J$ satisfy $E_3\subset J$ and $[r]\setminus J\supset\tilde E_1\cup E_2$, so $J\in\mathcal I$, and their degrees lie in $[\beta+1,D-1]$. As in the proof of Lemma~\ref{lem:chainrule}, using Lemma~\ref{lem:telescope} with $J=[r]\setminus(\tilde E_1\cup E_2)$ and $S=E_3$, then its second identity with $J=\tilde E_1\cup E_2$, and (P2), Lemma~\ref{lem:smallterm} and \eqref{eq:sumsmall}, we get
\[
 v\le-K+\E_\U\log f_{E_3}(G_{E_3})+o(1)(1+M).
\]
The set $E_3$ belongs to $\mathcal I$, since its complement contains $\tilde E_1$; so $D_{E_3}\le M$, and as in the previous subsection, Lemma~\ref{lem:KL}(1) with $f_{E_3}^2$ and Proposition~\ref{prop:blocks}(1) give $\E_\U\log f_{E_3}(G_{E_3})\le\frac12M+o(1)$. Hence
\begin{equation}\label{eq:second-order}
 K\le-v+\tfrac12M+o(1)(1+M).
\end{equation}

\emph{Conclusion.} The product $f_{\tilde E_1}(G_{\tilde E_1})f_{E_2}(G_{E_2})$ is a function of $\mathcal L$, positive under $\U$. By Lemma~\ref{lem:KL}(1) with $P=\mathcal L_\U(\mathcal L)$ and $\Qlaw$, and by Proposition~\ref{prop:blocks}(2), which applies by (P3) since $s_{\tilde E_1},s_{E_2}\ge b$,
\[
 \E_\U\log f_{\tilde E_1}(G_{\tilde E_1})+\E_\U\log f_{E_2}(G_{E_2})\le K+\log\E_\Qlaw\bigl(f_{\tilde E_1}(G_{\tilde E_1})f_{E_2}(G_{E_2})\bigr)=K+o(1).
\]
With \eqref{eq:first-order} and \eqref{eq:second-order}, $v+M\le-v+\frac12M+o(1)(1+M)$, that is, $2v+\frac12M\le o(1)(1+M)$. As $v\ge-o(1)$, we get $\frac12M(1-o(1))\le o(1)$, so $M=o(1)$, and then $v\le o(1)$. With the lower bound, $v=o(1)$.

\medskip
In all cases $v=o(1)$, and the terms $o(1)$ depend only on $\Delta$, $\omega$ and $N$. Together with the reduction, this proves Theorem~\ref{thm:A}(b), and Theorem~\ref{thm:A} is proved. \qed

\begin{remark}\label{rem:proof-b}
(1) The hypothesis $\sigma\le\frac12N^{1/100}$ is used only through \eqref{eq:mixed} and through the weaker bound $\sigma\le N^{1/100}$ (in (P2) and to bound $s_S$ from below), so the proof gives Theorem~\ref{thm:A}(b) with $N^{1/100}-2b-2\Delta$ in place of $\frac12N^{1/100}$. The exponent $1/100$ is that of Proposition~\ref{prop:blocks}.

(2) For one large colour, the family $\Ib$ and the order of revelation are those of \cite[Section~3.6]{B2}; for no large colour, the argument is that of \cite[Sections~3.3--3.5]{B2}. In both cases all the intermediate colours, whatever their degrees, are kept in the mixed lists, and the argument needs only \eqref{eq:mixed}, that is, Proposition~\ref{prop:blocks} for lists of total degree at most $N^{1/100}$. For two large colours, the new point is the term $\E_\U\log f_\Gamma(G_\Gamma)$, the logarithm of the normalised number of $d_{L'}$-factors of $G_\Gamma$, which Lemma~\ref{lem:K} controls.
\end{remark}

%% file: sections/09-open.tex
\section{The corollary and the open cases}\label{sec:open}

\subsection{Proof of Corollary~\ref{cor:HM}}
Since $u(s)\in[-\frac14,-\frac16]$ for $s\ge1$, $\abs{\frac1N\sum_iu(d_i)}\le r/(4N)\le\tau_N/4$ for the lists of the corollary. So \eqref{eq:main} gives $R(\dd)/\Phi(\dd)=\exp(o(1))$, uniformly. \qed

\subsection{Three large factors and intermediate factors}\label{ss:open-three}
Let $\dd$ have at least three large colours and a nonempty set $E$ of intermediate colours, of total degree at most $\frac12N^{1/100}$. We discuss the upper bound, which is the main obstacle. (The lower bound also needs care: a large colour removed from a graph whose complement has degree less than $N/\omega$ is not covered by Lemma~\ref{lem:step}(3).) In Section~\ref{sec:proof-b}, the chain rule has two sides, each ending with a group of colours kept until the end: the mixed list $E\cup E_b$ on one side, controlled by Proposition~\ref{prop:blocks}, which requires a total degree at most $N^{1/100}$; and the set $\Gamma$ of large colours on the other side. A large colour cannot be put on the side of $E\cup E_b$: it could not be kept in the final list, whose total degree would be too large, and its removal from a union $G_{J'}$ with $J'\supset E\cup E_b$ would leave a remainder that need not be of degree at least $N/\omega$ when it is the last large colour of that side, so that Lemma~\ref{lem:K} does not apply. So all the large colours must lie in $\Gamma$, and the argument needs
\[
 \E_\U\log f_\Gamma(G_\Gamma)\le o(1)(1+M_\flat)\qquad\text{with }\abs\Gamma\ge3 .
\]
For $\abs\Gamma=2$ this is Lemma~\ref{lem:K}, because $f_\Gamma(H)=X(H,d_{L'})$. For $\abs\Gamma\ge3$, $f_\Gamma(H)$ is an average, over a uniform factor $F$ of $H$ of the first large degree, of $X(H,d)\,f_{\Gamma'}(H\setminus F)$ with $\abs{\Gamma'}=\abs\Gamma-1$; but the law of $H\setminus F$, for a fixed typical $H$, is not known to be close to a uniform law, and Lemma~\ref{lem:spectral-random} gives no information on its spectral norm. Theorem~\ref{thm:C} needs no codegree condition, so what is missing is a spectral statement of the following kind: for a typical host $H$ and a uniform $d$-factor $F$ of $H$, with $d$ and the degree of $H\setminus F$ at least $N/\omega$, the graph $H\setminus F$ has $\rho\le2N^{3/4}$ with a probability close enough to $1$ to absorb the bounds of Lemmas~\ref{lem:UB} and~\ref{lem:crude} on the other hosts. We expect that the general form of \cite[Lemma~5.1]{RF}, which applies to factors of any host, gives such a statement, but we have not written this argument.

\subsection{Intermediate degrees of larger total degree}
When the intermediate degrees add up to more than $\frac12N^{1/100}$ (last row of Table~\ref{tab:regimes}), the proof of Section~\ref{sec:proof-b} still applies up to $N^{1/100}-2b-2\Delta$ (Remark~\ref{rem:proof-b}). Beyond $N^{1/100}$, the intermediate colours can neither be kept in a final list, since Proposition~\ref{prop:blocks} requires a total degree at most $N^{1/100}$, nor be removed one at a time: Theorem~\ref{thm:local} concerns demands at most $\Delta$, and Theorem~\ref{thm:C} requires $\min\{d,s-d\}\ge N/\omega$ with $\omega=o(\log N)$, which fails for a demand $d=O(N/\log N)$. This is the obstruction described for case~($\beta$) in \cite[Remark~3.12]{B2}. For a bounded number of factors, the main theorem of \cite{RF} covers all degrees, conditionally on \cite[Theorem~1.2]{IM}.

\subsection{The threshold \texorpdfstring{$N/\omega$}{N/omega}}
The hypothesis $\omega=o(\log N)$ is used in the proof of Theorem~\ref{thm:C}, mainly through $\e^{O(\omega)}=N^{o(1)}$: the main term $\e^\Xi$ of Theorem~\ref{thm:box} may be as small as $\e^{-1.7\omega}$, and it must dominate an absolute error $N^{-1/5}$. It is also used to sum the errors $\eps_N$ and $\eta_N$ over fewer than $2\omega$ large removals. Degrees between $\frac12N^{1/100}$ and $N/\omega$ are treated by Theorem~\ref{thm:A} only through Theorem~\ref{thm:B2main}: in case (b) each intermediate degree is at most $\frac12N^{1/100}$.

\subsection{Formal verification}\label{ss:formal}
\leanstatus{} \auditstatus{} The code is in the folder \texttt{few-large-degrees/lean} of the repository \url{https://github.com/emmavine/asymptotic-combinatorics}.

The formal statements and their proofs are:
\begin{itemize}
\item for Theorem~\ref{thm:A}, \leanname{LargeDegrees.TheoremA} and \leanname{LargeDegrees.theoremA};
\item for Corollary~\ref{cor:HM}, \leanname{LargeDegrees.CorollaryB} and \leanname{LargeDegrees.corollaryB}, stated for every $\Delta\ge0$;
\item for Theorem~\ref{thm:C}, in the form described above, \leanname{LargeDegrees.TheoremPRate} and \leanname{LargeDegrees.theoremPRate}, together with the form $\abs{X(H,d)-1}\le\eps/\omega(N)$ for $N\ge N_0(\omega,\eps)$, \leanname{LargeDegrees.theoremP}, used in the proof of Theorem~\ref{thm:A}.
\end{itemize}
These proofs depend only on the three standard axioms \leanname{propext}, \leanname{Classical.choice} and \leanname{Quot.sound}. The formal proofs follow the written ones, with the following differences.
\begin{itemize}
\item The spectral estimate for random regular graphs is formalised with the threshold $\sqrt N\log N$, which matches the formal form of Theorem~\ref{thm:C}.
\item In the proof of Theorem~\ref{thm:box}, the formal proof bounds $\PP(g\notin\mathsf C)$ by Markov's inequality instead of a Gaussian tail. It also uses its own explicit constants.
\item Lemma~\ref{lem:UB} is proved formally, but no formal proof above uses it, just as no written proof of these results does.
\item The removal chains of Sections~\ref{sec:proof-a} and~\ref{sec:proof-b} are formalised with sub-probabilities in place of the maximal couplings of Lemma~\ref{lem:chain}.
\end{itemize}
The results of \cite{B2} used in the formal proof are theorems of the formalisation of \cite{B2}, not hypotheses (Section~\ref{ss:B2}).

%% file: sections/declaration.tex
\section*{Declaration}

\emph{Use of AI tools.} This work relies heavily on AI systems. The results, including their main ideas, were found, the proofs were written and checked, and this article was written with Claude (Anthropic; the models Opus~5.6, Opus~5.5 and Sonnet~5.6, used through Claude Code). In particular, the self-contained proof of Theorem~\ref{thm:C} (Section~\ref{sec:typical}) was found and written with Claude Opus~5.5, and the formal proofs in Lean were written with Claude Opus~5.6 and Sonnet~5.6. \leanstatus{} \auditstatus{}